\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,listings}
\usepackage[bottom]{footmisc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact certificates for modular Sidon--Ramsey numbers, cyclic lifts and anti-Ramsey partitions},pdfauthor={Yang-Guang Yang}}
\usepackage{etoolbox}
\makeatletter
\ifpatchable{\LT@output}{\vss}{%
  \patchcmd{\LT@output}{\vss}
    {\vskip 0pt plus \maxdimen minus \normalbaselineskip}
    {}{\PackageError{finite-colouring}{First longtable glue patch failed}{}}
  \patchcmd{\LT@output}{\vss}
    {\vskip 0pt plus \maxdimen minus \normalbaselineskip}
    {}{\PackageError{finite-colouring}{Second longtable glue patch failed}{}}
}{}
\begingroup
\edef\FCC@check{\noexpand\in@{\string\vss}{\meaning\LT@output}}
\FCC@check
\ifin@
  \PackageError{finite-colouring}{Infinite longtable output glue remains}
    {The longtable compatibility patch could not be applied safely.}
\fi
\endgroup
\makeatother

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\SR}{\overline{\mathrm{SR}}}

\setlist{nosep}
\begin{document}
\begin{center}
{\LARGE\bfseries Exact certificates for modular\\[3pt]
Sidon--Ramsey numbers, cyclic lifts\\[3pt]
and anti-Ramsey partitions\par}
\vspace{12pt}
{\large \href{https://orcid.org/0000-0001-9236-7544}{Yang-Guang Yang}\textsuperscript{*}\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{Corresponding author. \href{mailto:yangyangguang1991@gmail.com}{\texttt{yangyangguang1991@gmail.com}}}
\endgroup
\begin{abstract}
We give exact certificates for three finite colouring problems.
First, for the least modulus whose cyclic group has no partition into at most
$r$ Sidon sets, with repeated summands allowed, we obtain
$\SR(8)=58$, $\SR(9)=74$, $\SR(10)=81$, $\SR(11)=100$,
$\SR(12)=121$, $\SR(13)=131$, $\SR(14)=155$, $\SR(15)=181$, and $\SR(16)=209$.
The single-set obstructions are known results; the lower bounds are established
by explicit partitions at every smaller modulus. We reproduce the required
obstructions at orders $74$, $81$, $100$, $121$, $130$, $131$, and $155$
by exhaustive integer computations. The two new upper bounds use the published
thirteen- and fourteen-mark spectra. We also prove that every thirteen-colour
Sidon partition at order $130$ has trivial affine stabilizer, give an exact
binary lifting criterion, and distinguish a two-orbit construction at order
$154$ from an impossible single-orbit construction.
Second, we classify the pairs of row and column degree profiles of
$C_4$-free bipartite graphs on $27+27$ vertices with a specified free,
part-preserving $C_3$ action and $141$ or $144$ edges. There are respectively
nine and three pairs up to transposition, and every pair has an explicit
cyclic lift. We give an exact linear-equation and disequality criterion over
$\F_3$ for such lifts, an unsigned pattern with no lift, and a rigidity
calculation for one specified $147$-edge template. These are local
restrictions on a five-colouring of the $27\times27$ grid.
Third, we give independent finite certificates for the anti-Ramsey partition
values $\operatorname{ar}^{*}(8)=37$, $\operatorname{ar}^{*}(9)=58$ and
$\operatorname{ar}^{*}(10)=128$, including the associated sufficiently-large
matching instances. Janji\'c, Kam\v{c}ev and Tukara gave the lower constructions.
The eight-point certificate appeared in our first version. A subsequent
preprint by Kapre presents a general formula including all three values;
our finite searches provide a separate, reproducible upper-bound method
and cross-check, not a claim to the general formula or to first public
solutions of the nine- and ten-point instances.
All data and the programs needed to reproduce the finite claims accompany
the source.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 05D10. Secondary 05C35, 11B13.}

\section{Introduction and scope}
Two elementary conditions recur in cyclic colouring problems: a difference
must not be represented twice inside a colour class, and two vertices must
not have two common neighbours of the same colour. The first is the Sidon
condition and the second excludes a monochromatic rectangle. We study two
finite instances of these conditions and a third problem concerning colours
of subsets and rainbow partitions. The three parts are mathematically
independent. They are collected here with complete finite proof domains,
literal certificates and reproducible exact computations.

Part I determines nine modular Sidon--Ramsey numbers. All seven original single-set
obstructions used here were already recorded in the tables of
Davydov et al.~\cite[Section 6 and Table 6.1]{DavydovTables},
which draw on earlier tables and computations. Buratti and
Stinson~\cite[Theorem 2.3]{BS} give a convenient complete statement
of the smaller modular Golomb-ruler spectra; Gordon~\cite[Section III]{Gordon}
independently confirms these obstructions and states the twelve-point
spectrum needed at order $155$. The thirteen- and fourteen-mark spectra
also give the obstructions at $181$ and $209$. Delgado, Montejano, Ruiz and
Trujillo~\cite{Delgado} developed the modular Sidon--Ramsey parameter.
Combining their Tables~1 and~2 gives upper bounds
$58,82,92,111,134,157,184$ for eight through fourteen colours;
the first six also appear in the earlier thesis of
Delgado Ord\'o\~nez~\cite[Table~5.3, p.~88]{DelgadoThesis}.
Our contribution here is
the complete lower-bound certificate at every modulus before the respective
obstruction, together with small independently reproducible proofs of the
needed single-set obstructions. We also prove affine
asymmetry for every thirteen-colour partition at order $130$. Its
orbit-to-transversal reduction uses the existing framework of Buratti and
Stinson~\cite[Section 4]{BSR}; we give the additional finite exclusions
and the full involution and order-three analysis. We do not claim the
single-set nonexistence results or that framework as new.

The fourteen-colour witnesses include the known resolvable construction
at order $140$~\cite[Table 1 and Lemma 4.4]{BSR}, as well as explicit
certificates for every order through $154$. We give the full parity
criterion for lifting an arbitrary injectively projected block from
$\Z/m\Z$ to $\Z/2m\Z$, including the orientation correction and the
number of complementary lift pairs. This elementary lifting calculation
is stated without a priority claim for projection or parity lifting.

The modular parameter must be distinguished from the interval parameter
$\mathrm{SR}(r)$, in which the ground set is $[n]=\{1,\ldots,n\}$ and sums
are taken in the integers. Recent exact computations and bounds for this
interval version include Espinosa-Garc\'ia and Pellicer~\cite{EP} and
Rold\'an-Pensado, Raggi and Garibay~\cite{RRG}. An interval colouring need
not remain Sidon after reduction modulo $n$, and a modular colouring at one
order does not automatically give one at a smaller order. The proofs below
therefore certify every required modulus separately.

Part II concerns the still different problem of colouring the edges of
$K_{27,27}$ without a monochromatic $C_4$, under a specified free $C_3$
action. The five-colour bipartite Ramsey number $b_5(2)$ is the least $n$
for which every five-colouring of $K_{n,n}$ has a monochromatic $C_4$.
The bound $b_5(2)\leq28$ is due to Dybizba\'nski, Dzido and
Radziszowski~\cite{DDR}; Davies's $26\times26$ construction gives
$b_5(2)\geq27$~\cite{Davies26}. The numerical value $z(27)=147$
was already recorded by Collins et al.~\cite[Table 3]{CRWR}, who
attribute the later entries to Afzaly and McKay's 2015 computations.
We give a self-contained proof of this bound and its equality degrees
by specializing Davies's argument~\cite{DaviesZ}. The new local
classification describes individual colour graphs and does not assert
that five such graphs can, or cannot, be packed together.

Part III records independent finite certificates for the eight-, nine- and
ten-point anti-Ramsey partition parameters of Janji\'c, Kam\v{c}ev and
Tukara~\cite{JKT}. Their lower construction already gives $37$, $58$ and
$128$ colours, respectively. Su~\cite{Su} determined the preceding value
$\operatorname{ar}^{*}(7)=17$ and stated the pair-confinement and
allowed-domain rules, singleton integer-partition reduction and greedy
clique bounds used in this line of computation. We credit these ingredients.
The eight-point exhaustive upper bound was published in the first version
of this paper (24 December 2026).

Kapre's author preprint of 26 December 2026~\cite{Kapre} presents a general
proof of the formula asked for in~\cite[Question 6.1]{JKT}:
\[
 \operatorname{ar}^{*}(r)=
 \binom{r-1}{\lceil r/2\rceil}+c(\lceil r/2\rceil),\qquad r\geq5,
\]
where $c(m)=\nu_2(m)+\nu_3(m)+2\sum_{p\geq5}\nu_p(m)$, the sum is over
primes, and $\nu_p$ is the prime-adic multiplicity. It specializes to the
three values above, and the matching reduction in~\cite{JKT} gives the
corresponding sufficiently-large matching consequences. Neither the
general formula nor those general consequences are results of the present
paper. We retain our independently reproducible finite upper certificates
as an alternative method and cross-check of the small instances; we make
no claim to the first public solution of the nine- or ten-point instance.

In reviewing Kapre's public v1, we noted that the stability estimate in
equation~(6) uses $u-v-1/(16k)$ where the preceding displayed inequalities
give $u-v-u/(16k)$. Under the stronger hypothesis used for the exact
maximum alone the corresponding coefficient is $u-v$, so the original threshold is
conservative for that purpose. With the corrected
stability coefficient we independently reran both publicly supplied
finite arithmetic checking procedures, covering all 120 orders from
$8$ through $127$; the integer-based check covered 2712 iterations.
The stated stopping tests still passed. This is a technical check of
that arithmetic step, not a complete formal verification or peer review
of the external general proof, and we do not use it in our finite
proofs of the three values.

\begin{lemma}[Standard difference construction]\label{lem:bridge}
Let $G$ be a finite abelian group and let $S\subseteq G$. Form a bipartite
graph with two copies of $G$, joining $x$ on the left to $y$ on the right
when $y-x\in S$. This graph is $C_4$-free if and only if every nonzero
ordered difference of elements of $S$ has at most one representation.
Consequently a Sidon partition of $G$ gives a rectangle-free colouring
of $G\times G$.
\end{lemma}
\begin{proof}
For distinct left vertices $x,x'$, a common neighbour $y$ gives the ordered
pair $(y-x,y-x')$ in $S^2$ with difference $x'-x\ne0$. Conversely every
such pair gives one common neighbour. Thus two common neighbours are
equivalent to a repeated nonzero difference. Apply this to each colour.
\end{proof}
This is the classical difference-packing mechanism; its bipartite
Cayley-graph formulation appears in Collins et al.~\cite[Proposition 5]{CRWR}.
Compare Ling~\cite[Theorem 3.1]{Ling} for a related construction in a
complete graph. No novelty is claimed for this lemma.

\part{Modular Sidon partitions}
\section{Definitions and the seven exact values}
\begin{definition}
A subset $S\subseteq\Z/n\Z$ is \emph{Sidon} if $a+b=c+d$ with
$a,b,c,d\in S$ implies equality of the unordered pairs
$\{a,b\}=\{c,d\}$, with multiplicity. In particular, $a=b$ is allowed.
Set
\[
\SR(r)=\min\{n\geq1:\Z/n\Z\text{ has no partition into at most }
r\text{ Sidon sets}\}.
\]
\end{definition}
The parameter is finite: a Sidon set of cardinality $k$ has
$k(k-1)\leq n-1$, so a fixed number of classes cannot cover all
sufficiently large cyclic groups. The difference formulation follows by
rewriting $a-b=c-d$ as $a+d=c+b$. Distinct ordered pairs representing
the same nonzero difference give a nontrivial sum equality. Conversely a
nontrivial sum equality rearranges into a repeated nonzero difference.

\begin{theorem}\label{thm:modular}
\[
\boxed{\begin{gathered}
\SR(8)=58,\quad\SR(9)=74,\quad\SR(10)=81,\\
\SR(11)=100,\quad\SR(12)=121,\quad\SR(13)=131,\\
\SR(14)=155.
\end{gathered}}
\]
\end{theorem}
\begin{proof}
At order $58$, an eight-element Sidon set would have $56$ distinct
nonzero ordered differences. The involution $29$ cannot occur, since
reversing its ordered pair would give the same difference. The remaining
$56$ nonzero residues must all occur. Exactly $28$ of them are odd.
If $a$ of the eight elements are even, this forces
$2a(8-a)=28$, which has no integral solution. Every Sidon set at this
order has size at most seven, so eight classes cover at most $56<58$
points. This reproduces a known upper bound~\cite{Delgado,DelgadoThesis,BS}.

At orders $74$ and $81$ there is no nine-element Sidon set.
This is part of Buratti and Stinson's classification
\cite[Theorem 2.3]{BS}; Sections~\ref{sec:74} and~\ref{sec:81}
give exhaustive reproductions of these instances. Nine classes at order
$74$ cover at most $72$ points, and ten classes at order $81$ cover
at most $80$ points. Likewise no ten-element Sidon set exists at
order $100$~\cite[Theorem 2.3]{BS}, so eleven classes cover at most
$99$ points. Section~\ref{sec:100} gives a complete reproduction of
this known obstruction. At order $121$, there is no eleven-element
Sidon set~\cite[Theorem 2.3(9) and Table 1]{BS}. Twelve classes
therefore cover at most $120$ points. Section~\ref{sec:121}
independently reproduces this additional known obstruction. At order
$131$ the same published spectrum excludes eleven-element Sidon sets,
so thirteen classes cover at most $130$ points. Section~\ref{sec:121}
also reproduces this obstruction.
At order $155$, no twelve-element Sidon set exists, as recorded in
Davydov et al.~\cite[Section 6 and Table 6.1]{DavydovTables} and in
Gordon's complete twelve-point spectrum~\cite[Section III]{Gordon}:
\[
\{133,156,158,159\}\ \cup\ \{n\geq161\}.
\]
Thus fourteen classes cover at most $14\cdot11=154$ points.
Section~\ref{sec:155} gives a further independent reproduction.

For the lower bounds, Appendix~\ref{app:words} gives an eight-colouring
at each order $1\leq n\leq57$, a nine-colouring at each order
$58\leq n\leq73$, a ten-colouring at each order $74\leq n\leq80$,
an eleven-colouring at each order $81\leq n\leq99$,
a twelve-colouring at each order $100\leq n\leq120$, a
thirteen-colouring at each order $121\leq n\leq130$, and a
fourteen-colouring at each order $131\leq n\leq154$.
For each colour, all unordered sums, including repeated summands, are
distinct modulo its order. The verifier enumerates these sums and
independently enumerates the nonzero ordered differences. A further
implementation checks the ordered-sum convolution. Each verification
includes coverage and colour-count checks. Thus every modulus below
each threshold has a partition with the required number of colours,
which proves all seven equalities.
\end{proof}

The check totals, separated by lower bound, are
\begin{center}
\begin{tabular}{rrrr}
\toprule
Orders & Nonempty classes & Unordered sums & Ordered differences\\
\midrule
$1$--$57$ & 428 & 4824 & 6342\\
$58$--$73$ & 144 & 4368 & 6640\\
$74$--$80$ & 70 & 2352 & 3626\\
$81$--$99$ & 209 & 7894 & 12368\\
$100$--$120$ & 252 & 11810 & 19000\\
$121$--$130$ & 130 & 6700 & 10890\\
$131$--$154$ & 336 & 19185 & 31530\\
\midrule
Total & 1569 & 57133 & 90396\\
\bottomrule
\end{tabular}
\end{center}
These are audit totals; the proof requires the actual collision and
coverage checks, not merely agreement with the counts.

\section{The known order-74 obstruction: a finite reproduction}\label{sec:74}
Suppose $S\subseteq\Z/74\Z$ is Sidon and $|S|=9$. Its $72$
differences are precisely the residues other than $0$ and $37$.
Reduction modulo $37$ is injective on $S$ and gives a nine-element set
$A\subseteq\Z/37\Z$ in which every nonzero ordered difference
has multiplicity two. Since difference $1$ occurs, translation puts
$0$ and $1$ in $A$.

\begin{lemma}\label{lem:37}
The nine-element subsets $A\subseteq\Z/37\Z$ containing $0,1$
whose nonzero ordered differences each have multiplicity two are exactly
the eight sets in Table~\ref{tab:37}.
\end{lemma}
\begin{proof}[Exhaustive proof]
Start with the increasing list $(0,1)$. At a node containing $k<9$
entries, try the next integer $x$ from the last entry plus one through
$37-(9-k)$. For each old entry $y$, add $x-y$ and $y-x$ modulo $37$
to the difference counts, rejecting if any count exceeds two. Every
increasing nine-element candidate occurs on exactly one branch. The
upper endpoint only removes nodes with too few integers left to reach
size nine. A repeated difference cannot be repaired by adding entries.
At size nine there are $72$ differences in $36$ nonzero residues, so
the upper bound two must be an equality everywhere. The complete node
counts at sizes $2$ through $9$ are
\[
1,\ 29,\ 431,\ 4086,\ 23010,\ 50965,\ 10148,\ 8.
\]
The proof program outputs the eight sets. A second implementation uses
unsigned circular distances in reverse order.
\end{proof}

\begin{table}[htbp]
\centering\small
\begin{tabular}{rl l}
\toprule No. & Set $A$ & XOR distances\\\midrule
1 & $\{0,1,3,7,17,24,25,29,35\}$ & $\{1,2,4,5,6,7,8,10,14\}$\\
2 & $\{0,1,3,8,12,14,17,18,30\}$ & $\{1,2,3,4,5,7,10,12,13\}$\\
3 & $\{0,1,3,9,13,14,21,31,35\}$ & $\{1,2,4,5,6,7,8,10,14\}$\\
4 & $\{0,1,4,6,10,15,17,18,25\}$ & $\{1,2,3,4,5,7,10,12,13\}$\\
5 & $\{0,1,5,11,13,14,16,20,30\}$ & $\{1,2,4,5,6,7,8,10,14\}$\\
6 & $\{0,1,8,18,22,24,25,27,33\}$ & $\{1,2,4,5,6,7,8,10,14\}$\\
7 & $\{0,1,8,20,21,24,26,30,35\}$ & $\{1,2,3,4,5,7,10,12,13\}$\\
8 & $\{0,1,13,20,21,23,28,32,34\}$ & $\{1,2,3,4,5,7,10,12,13\}$\\
\bottomrule
\end{tabular}

\caption{All normalized projections at order $37$. The last column
specifies nine unsigned distances whose lift equations sum to $0=1$
in $\F_2$.}\label{tab:37}
\end{table}

Identify $\Z/74\Z$ with $\Z/37\Z\times\F_2$ and give each
point of $A$ a second coordinate $b_i\in\F_2$. For every unsigned
distance $d\in\{1,\ldots,18\}$, exactly two unordered pairs
$\{i,j\}$ and $\{k,l\}$ represent that distance. Their
second-coordinate differences must differ, so
\begin{equation}\label{eq:parity}
b_i+b_j+b_k+b_l=1.
\end{equation}
For each row of Table~\ref{tab:37}, sum the equations indexed by its
nine listed distances. Every variable occurs an even number of times,
while the right side is the sum of nine ones, giving $0=1$. The
program checks these short certificates directly. Alternatively, fix
the lift of zero by translation by $37$ and test all $2^8=256$ lifts
of each set. Direct sum tests reject all $2048$ possibilities.

\section{The known order-81 obstruction: a finite reproduction}\label{sec:81}
If a nine-element Sidon set $S\subseteq\Z/81\Z$ existed, its $36$
unordered pairs of distinct elements would have distinct circular
distances in $\{1,\ldots,40\}$. Only $13$ of these distances are
divisible by three. Some pair therefore has unit difference. An affine
automorphism of $\Z/81\Z$ sends its two elements to $0,1$.

Enumerate increasing extensions of $(0,1)$, trying the next entry $x$
up to $81-(9-k)$ when the current size is $k$. One implementation
rejects a repeated circular distance; another maintains the unordered
sums, including the diagonal sums. Adding $x$ introduces $2x$ and
$x+y$ for every old element $y$. Reject when one of these sums repeats
an old or new sum. Every normalized Sidon set is retained along its
unique increasing branch. The complete counts at sizes $2$ through $9$
are
\[
1,\ 71,\ 2253,\ 36645,\ 260498,\ 490778,\ 66206,\ 0.
\]
The zero final count excludes $S$. Both implementations check the full
count vector. This reproduces a case of~\cite[Theorem 2.3]{BS}, and
is not a new nonexistence theorem.

\section{The known order-100 obstruction: a finite reproduction}\label{sec:100}
Suppose $S\subseteq\Z/100\Z$ is Sidon with $|S|=10$.
Its $45$ unordered pairs of distinct elements have distinct circular
distances. Distance $50$ is forbidden: the corresponding ordered
differences would coincide. Among $1,\ldots,49$ there are exactly
$24+9-4=29$ nonunits modulo $100$. Hence some pair has unit
difference, and an affine automorphism sends its two elements to $0,1$.

Enumerate increasing extensions of $(0,1)$ to size ten, with the
same remaining-capacity bound as at order $81$. Keep the set of
unordered sums, including diagonal sums. Adding $x$ introduces
$2x$ and $x+y$ for each old element $y$; reject a branch if one of
these sums repeats an old or newly introduced sum. This rule removes
only sets that already violate the Sidon condition, so every normalized
candidate remains until either a collision is found or size ten is reached.
The complete node counts at sizes $2$ through $10$ are
\[
1,\ 88,\ 3500,\ 74458,\ 776940,\ 2947207,\ 2031988,\ 48304,\ 0.
\]
The first implementation represents the point set and its sum set by
integer bit masks. Cyclic rotation by $x$ gives the new sums $x+S$.
They are mutually distinct, and none equals $2x$ because $x\notin S$;
thus checking their union against the old sum mask is exact.
The zero terminal count excludes $S$. A separate implementation using
circular distances gives the same exclusion. Both implementations
perform their searches afresh from the specified domains; recorded
logs are not used as proof inputs.
This is an independent reproduction of the earlier classification
$\operatorname{MGR}(10)=\{91\}\cup\{v:v\ge107\}$
in~\cite[Theorem 2.3]{BS}, specialized to order $100$.

\section{The known obstructions at orders 121, 130 and 131}\label{sec:121}
We reproduce the nonexistence of eleven-element Sidon sets at each
of these three orders. The order-$130$ case will also imply the
class-size assertion in Theorem~\ref{thm:affine130}.
For $n=121$, the $55$ unordered pairs of such a set would have
distinct circular distances in $\{1,\ldots,60\}$. Only five are
nonunits. For $n=130$, the available distances are $1,\ldots,64$,
since $65$ is an involution. Exactly
$32+12+4-6-2=40$ of these are divisible by at least one of
$2,5,13$, hence are nonunits. For $n=131$, primality makes every
nonzero difference a unit. Thus in all three cases there is a pair
with unit difference, and an affine automorphism sends a pair to $0,1$.

We use the same increasing extension search as above, with an additional
affine test at sizes at most $d$, where $d=5$ for $n=121$ and
$d=6$ for $n=130,131$. Let $P=(p_1<\cdots<p_k)$ be
the current prefix. For every ordered pair $a,b\in P$ with
$\gcd(b-a,n)=1$, form the sorted image
\[
 f_{a,b}(P),\qquad
 f_{a,b}(x)=(x-a)(b-a)^{-1}\pmod n.
\]
Reject $P$ if any such image is lexicographically smaller than $P$.
This is a standard affine canonicity reduction; compare
\cite[Section III]{Gordon}. For clarity, its completeness in this
particular recursion is justified next.

Among all affine images of a hypothetical full set, choose the
lexicographically least increasing list $S$. It begins with $0,1$,
because some affine image contains them and no increasing list has a
smaller first pair. Let $P$ be the first $k$ elements of $S$.
If $f(P)<_{\rm lex}P$, the first $k$ elements of $f(S)$ are
coordinatewise no larger than the sorted list $f(P)$, since
$f(P)\subseteq f(S)$. Thus $f(S)<_{\rm lex}S$, a contradiction.
Every prefix of this representative survives the affine test.
Applying the test only for $k\le d$ can retain extra branches but
cannot remove this representative. Together with collision rejection
and the remaining-capacity endpoint, the search is complete for
nonexistence.

An unordered-sum implementation gives the accepted-node counts in
Table~\ref{tab:largeupper}. At current size $k$, it tries every next
entry from the last entry plus one through $n-(11-k)$.
\begin{table}[htbp]
\centering\small
\begin{tabular}{rrrr}
\toprule Size $k$ & $n=121$ & $n=130$ & $n=131$\\
\midrule
2 & 1 & 1 & 1\\
3 & 21 & 40 & 21\\
4 & 553 & 1365 & 603\\
5 & 9640 & 27405 & 11684\\
6 & 209389 & 320755 & 140911\\
7 & 1925419 & 3252269 & 1649089\\
8 & 5106569 & 10625938 & 6410769\\
9 & 1700331 & 5568744 & 4221724\\
10 & 10924 & 107757 & 119545\\
11 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Accepted prefixes in the complete eleven-point exclusions.
Affine filtering is applied through size five at order $121$ and
through size six at orders $130,131$.}\label{tab:largeupper}
\end{table}
A separate circular-distance implementation traverses candidate
extensions in the opposite order and uses reversed bit positions for
its affine comparison. It gives the same vector at each order. Both searches start
afresh from $(0,1)$, with no time or node limit. The zero terminal
counts exclude an eleven-point set at each of the three orders.
This computation reproduces the published spectrum
$\operatorname{MGR}(11)=\{120,133\}\cup\{v:v\ge135\}$
at these three orders~\cite[Theorem 2.3(9)]{BS}; the spectrum
and these nonexistence results are not claimed as new. They are also
recorded in the earlier tables~\cite[Section 6 and Table 6.1]{DavydovTables}.

\section{Structured witnesses and the role of construction}
Let $D\subseteq\Z/v\Z$ represent each nonzero ordered difference
exactly once. The sets $D-d$, $d\in D$, all contain zero. A nonzero
element in both $D-d$ and $D-e$ would give two representations of that
difference, so $d=e$. Every nonzero element lies in one translate.
Retaining zero in just one translate therefore gives a partition into
$|D|$ Sidon sets. Perfect cyclic difference sets are classical; see
Singer~\cite{Singer} and~\cite[Corollary 1.2]{BS}. This translate
partition is also given explicitly in~\cite[proof of Theorem~1]{EMRS}.

Suitable examples at the two boundary orders are
\[
\begin{split}
D_{57}&=\{0,1,3,13,32,36,43,52\},\\
D_{73}&=\{0,1,3,7,15,31,36,54,63\}.
\end{split}
\]
The order-$73$ word in the appendix comes from a different, also
verified, perfect difference set. Both are retained in the data;
their labelled partitions are not asserted to be identical.

For a concrete illustration of nonmonotonicity, the perfect difference set
\[
D_{91}=\{0,1,3,9,27,49,56,61,77,81\}
\]
gives a ten-colouring of $\Z/91\Z$ by the same classical translate
construction~\cite{Singer,EMRS}. All its $90$ nonzero ordered differences
are checked directly. Thus ten-colourability returns at order $91$
although the first failure is at $81$. This is why checking all smaller
moduli, rather than just a boundary modulus, is essential.

At order $80$ the appendix gives a balanced partition with ten classes
of size eight. An unbalanced partition uses the known ruler
\cite[Table 1]{BS}
\[
D=\{0,1,12,16,18,25,39,44,47\}\subseteq\Z/80\Z.
\]
Its elements have distinct residues modulo $10$, so the seven translates
$D+10i$, $0\leq i\leq6$, are pairwise disjoint: an equality first
gives the same member of $D$ by reduction modulo $10$, and then the
same translate because $|i-j|<8$. The remaining points split as
\[
\{2,3,13,15\},\qquad
\{6,23,29,33,34,53\},\qquad
\{8,37,43,63,70,71,73\}.
\]
Each passes the direct Sidon test. The class sizes are $9^7,7,6,4$,
so this partition is inequivalent to the balanced one under any
relabelling preserving colour classes.

At order $99$ the appendix gives eleven classes of size nine.
An additional balanced partition is retained in
\texttt{anc/certificates.json} and checked independently. We do not
assert that these two order-$99$ witnesses are inequivalent.

At order $119$, the certificate has eleven classes of size ten and
one class of size nine.
At order $120$, use the published ruler~\cite[Table 1]{BS}
\[
D_{120}=\{0,1,4,9,23,30,41,43,58,68,74\}.
\]
Its residues modulo $12$ are distinct. The eight translates
$D_{120}+12i$, $2\le i\le9$, are therefore pairwise disjoint:
an equality forces the same member of $D_{120}$ modulo $12$,
then $i=j$ because $|i-j|<10$. The four remaining classes are
\[
\begin{split}
&\{0,1,3,9,13,27,42,58\},\qquad
 \{4,12,15,21,35,39,51,80\},\\
&\{16,30,55,63,70,75,86,99\},\qquad
 \{23,41,43,53,68,74,87,111\}.
\end{split}
\]
The data verifier checks the ruler, the translates, the residual
classes and their full coverage. This gives class sizes $11^8,8^4$.
The base ruler and the translate mechanism are prior ingredients;
the literal partition is checked here.

For $121\le n\le130$, the supplied thirteen-colour partition has
$n-117$ classes of size ten and $130-n$ classes of size nine.
In particular, the order-$130$ partition is balanced, with thirteen
classes of size ten. The direct certificate tests check this profile
at every one of the ten orders. Its affine symmetry is addressed next.

The discovery searches for the other words are not needed in the proof
of Theorem~\ref{thm:modular}. The literal witnesses, rather than their
heuristic discovery histories, are the lower-bound certificates.

\section{The known order-155 obstruction: a finite reproduction}\label{sec:155}
The nonexistence of a twelve-point modular Golomb ruler at order $155$
is already recorded in the earlier tables~\cite[Section 6 and Table 6.1]{DavydovTables}
and in Gordon's spectrum~\cite[Section III]{Gordon}. We describe an
independent finite verification. A hypothetical twelve-point set has
$\binom{12}{2}=66$ distinct circular distances in $\{1,\ldots,77\}$.
Only $15+2=17$ of those residues are nonunits modulo $155$: the
multiples of $5$ and of $31$. Some difference is therefore a unit,
so an affine map sends a pair to $0,1$.

The first enumeration starts from $S=\{0,1\}$ and maintains the
increasingly ordered residues that individually extend $S$ to a Sidon
set. It explicitly checks each candidate by its new unordered sums,
including its double. After choosing a residue, it tests all remaining
candidates against the enlarged sum set. If fewer candidates remain
than the required number of points, the branch is discarded. This is
a necessary condition, since every later point must individually
extend the present set. The affine-prefix tests through size six use
the representative argument proved in Section~\ref{sec:121}.

The second enumeration maintains the same mathematical candidate set
using a different, exact compatibility rule.
\begin{lemma}[Compatibility of two extensions]\label{lem:pair-compatibility}
Let $n$ be odd, let $S\subseteq\Z/n\Z$ be Sidon, and let distinct
$x,y\notin S$ each individually extend $S$ to a Sidon set. Then
$S\cup\{x,y\}$ is Sidon if and only if
\[
y\notin \bigl(x+(S-S)\bigr)\ \cup\ \bigl((S+S)-x\bigr)
\ \cup\ (2x-S)\ \cup\ \tfrac12(x+S).
\tag{P}\label{eq:pair-compatibility}
\]
Here $S+S$ includes doubles and division by two is in $\Z/n\Z$.
\end{lemma}
\begin{proof}
The individual-extension assumptions already exclude collisions among
the old sums and the sums involving only one of $x,y$. A new collision
between $x+a$ and $y+b$, with $a,b\in S$, gives
$y=x+a-b$. A collision of $x+y$ with an old sum gives
$y\in(S+S)-x$. The equations $2x=y+a$ and $2y=x+a$ give the last
two forbidden families. These are all remaining cases: an equality
between $x+y$ and $x+a$ or $y+a$ would put $y$ or $x$ in $S$;
an equality with $2x$ or $2y$ would give $x=y$; and $2x=2y$
also gives $x=y$ since $n$ is odd. Conversely each forbidden family
gives one of the listed nontrivial sum collisions.
\end{proof}

Represent a subset of $\Z/n\Z$ by an integer with $n$ binary places.
Translation is cyclic rotation of this bit mask. The four sets in
\eqref{eq:pair-compatibility} can therefore be computed from the
stored difference set, sum set, reflected point set and halved point
set using four rotations. Removing them from the remaining candidates
gives exactly the permitted next candidates. Both enumerations cover
the entire normalized domain and use no time or node limit.

The complete accepted-prefix counts agree in the two implementations:
\begin{center}
\begin{tabular}{rr}
\toprule Size & Accepted prefixes\\\midrule
2 & 1\\
3 & 32\\
4 & 1097\\
5 & 25276\\
6 & 377015\\
7 & 5526374\\
8 & 28760498\\
9 & 23465780\\
10 & 674949\\
11 & 658\\
12 & 0\\
\bottomrule
\end{tabular}
\end{center}
There are $58\,831\,680$ accepted prefixes in total and no twelve-point
terminal set. The programs also agree on the affine-rejection and
candidate-cardinality-rejection vectors. The zero terminal count and
the completeness arguments above independently reproduce the known
order-$155$ obstruction. Diagnostic agreement alone is not used as a
substitute for the exhaustive domain and the safe pruning proof.

\section{Affine asymmetry at order 130}\label{sec:affine130}
An affine map of $\Z/130\Z$ is $x\mapsto ax+b$, where $a$ is a unit.
It stabilizes an unlabelled partition if it permutes its colour classes.
The group of all such maps has order $130\varphi(130)=6240$.
Here the symmetry assertion concerns these affine maps only.

\begin{theorem}\label{thm:affine130}
Every partition of $\Z/130\Z$ into at most thirteen Sidon sets has
thirteen classes of size ten and has trivial affine stabilizer.
\end{theorem}
\begin{proof}
Section~\ref{sec:121} reproduces the known nonexistence of an
eleven-element Sidon set at order $130$. Thus every class has at most
ten elements, and covering $130$ points with at most thirteen classes
forces thirteen classes of size ten.

We first give two finite exclusions used below. Identify the group with
$\Z/10\Z\times\F_{13}$ by the Chinese remainder theorem. Both
enumerations test distinctness of all unordered sums, including diagonal
sums, after each extension. This condition is hereditary: rejecting a
partial set with a collision never removes a Sidon extension.

\emph{Transversal exclusion.}
There is no Sidon set of the form
\[
 S=\{(i,f_i):0\le i\le9\}.
\]
A vertical translation gives $f_0=0$. If $f_1\ne0$, multiplication of
the vertical coordinate by $f_1^{-1}$ gives $f_1=1$; otherwise $f_1=0$.
These are group automorphisms followed by translation, so they preserve
the condition. Enumerate $f_1\in\{0,1\}$ and then independently
$f_i\in\F_{13}$ for $2\le i\le9$, rejecting exactly the partial
sets with a sum collision. The numbers of accepted prefixes of lengths
$1,\ldots,10$ are
\[
1,\ 2,\ 24,\ 264,\ 2400,\ 16184,\ 56122,\ 61191,\ 7018,\ 0.
\]
All $1\,861\,667$ attempted extensions are tested. No injectivity
condition on the function $f$ is imposed. In the terminology
of~\cite{BSR}, this excludes a $(130,10)$ resolvable modular Golomb ruler.

\emph{Reflection-pair exclusion.}
There is no Sidon set consisting of five disjoint orbit pairs $\{(i,j),(i,-j)\}$
with $j\ne0$. The sum of such a pair is $(2i,0)$, so distinct pairs
must use all five residues of $i$ modulo five. For each
$r=0,\ldots,4$, enumerate
\[
i\in\{r,r+5\},\qquad j\in\{1,2,\ldots,6\}.
\]
This lists each possible unordered pair once. Add pairs in increasing
order of $r$ and reject precisely a sum collision. The accepted-prefix
counts for zero through five pairs are
\[
1,\ 12,\ 120,\ 768,\ 1320,\ 0;
\]
all $26\,652$ attempted extensions are tested. Independently testing
the complete Cartesian product of $12^5=248\,832$ full candidates
also gives zero. A second implementation of both exclusions uses
ordered differences instead of sums. These complete finite domains
establish the two exclusions.

Let $H$ be the affine stabilizer of a partition as in the theorem.
No nonzero translation can fix one of its classes $S$: if $S+t=S$
with $t\ne0$, the ten ordered pairs $(x+t,x)$, $x\in S$, all give
the same nonzero difference. If the translation subgroup of $H$ were
nontrivial, it would contain a translation of prime order
$p\in\{2,5,13\}$. Its cycles on the thirteen classes have length
$p$, since it fixes none. Consequently $p=13$, and the classes are
the thirteen translates of one class by this subgroup. Disjointness
forces that class to meet each of its ten cosets in exactly one point.
In the above coordinates this is a transversal, already excluded.
This orbit and transversal mechanism is the standard one used in
the proofs of~\cite[Theorems 4.2 and 4.3]{BSR}; the order-$130$ exclusion is
the explicit finite calculation given here.

The multiplier map $H\longrightarrow(\Z/130\Z)^\times$ therefore
has trivial kernel. Since the unit group has order $48$, a nontrivial
$H$ would contain an element $g$ of prime order two or three.
Its permutation of thirteen classes fixes a class $S$, because
thirteen is divisible by neither prime. We exclude all possibilities
for this invariant ten-element Sidon set.

If $g$ has order three, its multiplier on $\Z/10\Z$ is one,
and its horizontal translation is zero. Its multiplier on $\F_{13}$
has order three, and a vertical translation conjugates its vertical
fixed point to zero. Every nontrivial point orbit is then a triple
with a common horizontal coordinate. Each triple consumes six distinct
nonzero differences in $\{0\}\times\F_{13}$; only twelve such
differences exist. Thus $S$ contains at most two triples and at least
four fixed points. Those fixed points lie in the coset
$\Z/10\Z\times\{0\}$, where a Sidon set has size at most three
by $k(k-1)\le9$. This is impossible.

For an involution, the possible nonidentity multiplier pairs in the
two coordinates are $(-1,1)$, $(-1,-1)$ and $(1,-1)$.
The identity pair would give a nonzero translation, already excluded.

For multiplier $(-1,1)$, the map is
$g(x,y)=(-x+a,y)$: its vertical translation must vanish.
Differences within its two-cycles lie in the horizontal parity class
$\{(u,0):u\equiv a\pmod2\}$ of size five. If $a$ is even,
zero is unavailable; if $a$ is odd, the involution $(5,0)$ is
unavailable. The remaining at most four differences permit at most
two two-cycles. Hence $S$ would contain at least six fixed points.
When $a$ is odd there are no fixed points. When $a$ is even the
fixed-point set is a coset of the subgroup of order $26$; six points
there would require $30>25$ nonzero differences. Both cases fail.

For multiplier $(-1,-1)$, write $g(z)=b-z$ in the cyclic group.
All two-cycles have sum $b$, so at most one lies in $S$.
The equation $2z=b$ has at most two solutions. Therefore
$|S|\le4$, again impossible.

Finally, for multiplier $(1,-1)$, a vertical translation puts the map
in the form $g(x,y)=(x+a,-y)$, where $a=0$ or $5$.
If $a=5$, there are five two-cycles in $S$. A cycle through $(i,j)$
has sum $(2i+5,0)$. These five sums must be distinct, so the five
values of $i$ modulo five are distinct. The ten horizontal coordinates
of $S$ are therefore all distinct, giving the excluded transversal.
If $a=0$, the fixed points lie in $\Z/10\Z\times\{0\}$,
which contains at most three points of $S$. The parity of $|S|=10$
forces zero or two fixed points. With two fixed points there are four
two-cycles: their four pair sums and the two diagonal sums of the fixed
points would be six distinct elements of
$\{(2r,0):r\in\Z/10\Z\}$, a set of size five. With no fixed
points, $S$ has exactly the five pairs in the reflection-pair exclusion.
This exhausts the prime-order elements and proves $H=\{1\}$.
\end{proof}

It follows that the number of unlabelled thirteen-class Sidon partitions
on the fixed labelled ground set $\Z/130\Z$ is divisible by $6240$.
Indeed, the affine group acts freely on this finite set, so every orbit
has size $6240$ by the orbit--stabilizer theorem. Here only the names of
the colour classes are disregarded; the ground-set labels are retained.
The quotient by the affine group counts affine isomorphism classes,
and the divisibility assertion concerns partitions before taking that quotient.

Buratti and Stinson's equivalence between cyclic resolvable configurations
and resolvable modular Golomb rulers~\cite[Theorems 4.1--4.3]{BSR}
provides the existing design-theoretic framework. Their Table~4 records
existence of a resolvable symmetric configuration at parameters
$(k,w)=(10,13)$, but this assertion is not necessarily cyclic
\cite[Remark 4]{BSR}; it does not supply a transversal at order $130$.
The theorem above concerns every Sidon partition at that order,
including partitions not generated by translates. The supplied partition
has also been checked directly against all $6240$ affine maps; that
single-witness check supplements, and does not replace, the universal proof.

\section{Fourteen-colour witnesses and binary lifts}\label{sec:fourteen}
For $131\leq n\leq140$, the certificate has $n-126$ ten-point
classes and $140-n$ nine-point classes. For $140\leq n\leq154$,
it has $n-140$ eleven-point classes and $154-n$ ten-point classes.
These profiles describe the supplied witnesses, not all possible
partitions. Every class is checked directly by both sums and differences.

At order $140$, a cyclic fourteen-class partition was already supplied
by the resolvable-ruler construction of Buratti and Stinson
\cite[Table 1 and Lemma 4.4]{BSR}. Their ten-point ruler
\[
R_{140}=\{0,1,3,7,18,26,42,55,64,69\}
\]
has distinct residues modulo ten. Its fourteen translates by multiples
of ten are disjoint and cover $\Z/140\Z$; within each translate,
all nonzero ordered differences are distinct. The displayed ruler and its translates are
also checked in the ancillary program. No novelty is claimed for this
order or for the resolvable-ruler mechanism.

The certificates at the three largest successful orders have different
explicit symmetries:
\begin{center}
\begin{tabular}{rll}
\toprule Order & Affine map & Orbits on colour classes\\\midrule
$152$ & $x\mapsto x+76$ & seven pairs\\
$153$ & $x\mapsto118x$ & ten fixed classes and two pairs\\
$154$ & $x\mapsto x+22$ & two orbits of length seven\\
\bottomrule
\end{tabular}
\end{center}
At order $152$ six pairs consist of eleven-point classes and one pair
of ten-point classes. At order $153$ there are thirteen eleven-point
classes and one ten-point class, and $118^2\equiv1\pmod{153}$.
These statements assert the displayed actions, without claiming that
they are the full affine stabilizers.

\subsection{An exact binary lifting criterion}
The following calculation extends the parity test used at order $74$
to arbitrary injective projections. The projection is not assumed to
be Sidon. Projection and lifting for difference configurations are
classical; see Gordon~\cite[Section 1 and Theorem 1]{GordonRDS}
for the relative-difference-set framework and its earlier sources.
We state the precise criterion needed here without claiming priority
for parity lifting itself.

\begin{theorem}[Binary lift criterion]\label{thm:binary-lift}
Let $m\geq1$ and let $S=\{s_1,\ldots,s_a\}\subseteq\Z/m\Z$
be nonempty, with distinct representatives $0\leq s_i<m$. For
$i<j$, put
\[
d_{ij}=\min\{|s_i-s_j|,m-|s_i-s_j|\},\qquad
h_{ij}=\boldsymbol1_{\,2|s_i-s_j|>m}.
\]
The lift $\{s_i+m\epsilon_i:1\leq i\leq a\}$ in $\Z/2m\Z$,
where $\epsilon_i\in\F_2$, is Sidon if and only if:
\begin{enumerate}[label=(\roman*)]
\item every projected distance $d\ne m/2$ occurs at most twice,
and the distance $m/2$, when integral, occurs at most once;
\item for the two pairs $\{i,j\}$ and $\{u,v\}$ in each repeated
distance class, the bits satisfy
\[
\epsilon_i+\epsilon_j+\epsilon_u+\epsilon_v
=1+h_{ij}+h_{uv}\quad\text{in }\F_2.
\tag{B}\label{eq:binary-lift}
\]
\end{enumerate}
If condition \textup{(i)} holds and the system in \textup{(ii)} is
consistent of coefficient rank $r$, there are $2^{a-r}$ lifted sets
and $2^{a-r-1}$ complementary pairs of lifted sets.
\end{theorem}
\begin{proof}
For a projected pair, its circular distance modulo $2m$ is $d_{ij}$
when $h_{ij}+\epsilon_i+\epsilon_j=0$ in $\F_2$, and $m-d_{ij}$
otherwise. For distinct projected distances these two-element sets
are disjoint; if $2d_{ij}=m$, the set has just one element.
No pair of lifted points has difference $m$, since the projection is
injective. In a cyclic group of order $2m$, distinct circular distances
different from $m$ are equivalent to distinct nonzero ordered
differences. Condition \textup{(i)} is therefore necessary. Within a
repeated projected distance class, the two orientation bits must
differ, which is exactly \eqref{eq:binary-lift}. These conditions
also suffice, proving both implications.

A consistent system of rank $r$ has $2^{a-r}$ solutions. Every
equation has even total coefficient sum, including when a repeated
index cancels. Thus the all-ones vector belongs to its kernel, so
$r\leq a-1$. Adding that vector translates the lifted set by $m$.
This action has no fixed lifted set, since the projection is injective
and $S$ is nonempty, and hence divides the count by two.
\end{proof}

\begin{corollary}[Translation-invariant partitions]\label{cor:binary-partitions}
Partitions of $\Z/2m\Z$ into $2k$ nonempty Sidon classes that are
preserved by translation by $m$ correspond to partitions of
$\Z/m\Z$ into $k$ nonempty blocks satisfying condition \textup{(i)}
and a consistent system \textup{(ii)}, together with a complementary
lift pair for each block. For a fixed such quotient partition, the
number of lifts with unlabelled colours is
\[
\prod_{S}2^{|S|-r_S-1}.
\]
The ground set is fixed and labelled; affine maps are not factored out.
\end{corollary}
\begin{proof}
No Sidon class can contain both $x$ and $x+m$, since their doubles
coincide. In particular a nonempty class cannot be fixed by translation
by $m$. The classes therefore occur in pairs $A,A+m$, and the
projection of each $A$ is injective. Such a pair covers exactly the
full inverse image of its projection. Distinct class pairs have
disjoint projections, which form the quotient partition. Conversely,
a complementary pair for each admissible block covers its full inverse
image in two disjoint Sidon classes, and these choices are independent.
The theorem gives the stated product count.
\end{proof}

For the fixed quotient of the displayed order-$152$ partition, the six
eleven-point blocks have binary rank $9$, and the ten-point block has
rank $6$. The corollary therefore gives exactly
\[
(2^{11-9-1})^6\,2^{10-6-1}=512
\]
unlabelled complementary-lift partitions of that fixed labelled ground
set with that fixed quotient. The program also constructs all $512$,
checks every resulting partition directly, and checks that they are
distinct. This is not a count of affine isomorphism classes or of all
half-translation-invariant partitions.

The orientation correction cannot be omitted: $\{0,1,4\}$ is not
Sidon modulo $5$, but it lifts to the Sidon set $\{0,1,4\}$ modulo
$10$. For this projection, omitting the $h$ terms incorrectly accepts
the non-Sidon lift $\{0,1,9\}$. A projected half-distance is also
allowed once: $\{0,2\}\subseteq\Z/4\Z$ lifts to a Sidon set in
$\Z/8\Z$, whereas the actual involution pair $\{0,4\}$ in that
larger group is forbidden. The ancillary independent programs exhaust
all $8178$ nonempty projected subsets for $1\leq m\leq12$ and all
$797\,148$ choices of lifting bits. They also compare the corollary
with every set partition of $\Z/2m\Z$ for $m\leq5$.

\subsection{Two translation orbits at order 154}
The two eleven-point bases
\begin{align*}
B_1&=\{2,31,43,44,74,89,122,124,128,138,145\},\\
B_2&=\{5,11,19,20,32,37,39,91,95,126,136\}
\end{align*}
give the fourteen classes $B_i+22j$, $i\in\{1,2\}$,
$0\leq j<7$, in the order-$154$ certificate. Each base has distinct
residues modulo $22$, and their two residue sets are complementary.
Thus their translates are disjoint and cover all $154$ points.
The $66$ unordered sums and $110$ directed differences of each base
are distinct. Translation preserves this property.

\begin{proposition}[Exclusion of a single translation orbit]\label{prop:single-orbit154}
No Sidon subset $B\subseteq\Z/154\Z$ has fourteen translates
$B+11j$, $0\leq j<14$, that partition $\Z/154\Z$.
\end{proposition}
\begin{proof}
Such a base would have eleven points and be a transversal of the
order-$14$ subgroup. Under the CRT identification
$\Z/154\Z\cong\Z/11\Z\times\Z/14\Z$, it would be
$\{(i,f_i):i\in\Z/11\Z\}$. The eleven cyclic adjacent
differences $f_{i+1}-f_i$ must be distinct in $\Z/14\Z$, because
their first coordinate is always $1$. Only eight residues of
$\Z/14\Z$ are nonunits. Some adjacent difference is therefore a
unit. Cyclically translate the first coordinate to put this pair at
$0,1$, translate the second coordinate, and multiply it by the
inverse unit. These affine maps preserve the Sidon
property and yield $f_0=0,f_1=1$.

For $i=2,\ldots,10$, try every value $f_i\in\{0,\ldots,13\}$.
One program rejects repeated nonzero ordered product-group differences.
A separate program tries the values in reverse order and rejects
repeated unordered sums, including doubles. A rejected collision
cannot disappear upon extension. The branches contain every
normalized function, with no injectivity restriction on its values.
Both complete enumerations have accepted-prefix counts, for lengths
$2$ through $11$,
\[
1,13,156,1572,12960,71306,164255,84042,2767,0,
\]
and each tries $4\,719\,008$ extensions. The zero terminal count
excludes the normalized transversal and hence the proposed partition.
\end{proof}
This proposition excludes the specified single-orbit construction;
the displayed two-orbit partition proves that arbitrary fourteen-class
partitions at order $154$ do exist.

\section{Fifteen and sixteen colours}
\label{sec:extended-modular}
\begin{theorem}\label{thm:extension}
The next two modular Sidon--Ramsey numbers are
\[
  \SR(15)=181,\qquad \SR(16)=209.
\]
\end{theorem}
\begin{proof}
Gordon's modular Golomb-ruler spectra for thirteen and fourteen marks
\cite[Section III, p.~4]{Gordon} are, respectively,
\[
 \{168,183\}\cup\{v:v\geq193\},\qquad
 \{183\}\cup\{v:v\geq225\}.
\]
Thus every strong Sidon set in $\Z_{181}$ has at most twelve elements,
and every such set in $\Z_{209}$ has at most thirteen.
The bounds follow by counting $15\cdot12$, $16\cdot13$ elements. We use the published spectra for these two
nonexistence assertions, rather than claim new ruler classifications.

For the lower bounds the data file \texttt{anc/extension\_data.json}
specifies a colour word at each order from 1 through 180 with at most
fifteen symbols, and from 1 through 208 with at most sixteen symbols.
Both lists are tested by independently counting distinct unordered
sums (including doubles) and ordered nonzero differences, within every
colour class. A second check uses the criterion
$|A\cap(A+d)|\leq1$ for each nonzero residue $d$.
All moduli are checked individually: one modular witness at a large
order does not imply any witness at a smaller order.
The fifteen-colour list has 1,957 classes, 16,290 entries,
83,969 unordered sums and 135,358 directed differences.
The sixteen-colour list has 2,405 classes, 21,736 entries,
119,960 unordered sums and 196,448 directed differences.
The attached standard-library checker gives the complete finite
positive certificate directly. 
\end{proof}

\subsection{Compact certificates for the terminal moduli}
At orders $176,178,179$, three affine involutions,
$x\mapsto 65x+88$, $x\mapsto x+89$, and $x\mapsto-x$,
respectively, pair six pairs of colour classes; three unpaired classes
complete each partition. Table~\ref{tab:affine15} gives the class sizes.
The actual words are supplied in the data file; the involution
identities are checked there without presupposing that all partitions
of these orders have such symmetries.
\begin{table}[ht]
\centering\small
\begin{tabular}{rll}
\toprule
Order&Involution&Class sizes\\\midrule
176&$65x+88$&$12^{12},11^2,10$\\
178&$x+89$&$12^{13},11^2$\\
179&$-x$&$12^{14},11$\\\bottomrule
\end{tabular}
\caption{Fifteen-colour terminal constructions. Exponents give multiplicities.}
\label{tab:affine15}
\end{table}

At order 207, choose the following eight sets $A_i$:
\begin{center}\scriptsize
\begin{tabular}{r l}
1 & 36,39,41,45,58,72,83,93,111,123,143,169,184\\
2 & 32,53,57,62,63,81,89,101,142,155,188,202,205\\
3 & 25,51,54,85,90,104,115,136,137,160,177,195,204\\
4 & 16,20,21,35,68,76,112,134,140,147,158,174,197\\
5 & 13,15,28,31,86,109,110,116,120,152,161,173,200\\
6 & 4,11,26,29,42,43,79,88,99,151,157,185,206\\
7 & 17,59,74,75,77,113,127,138,146,159,183,189,193\\
8 & 0,37,44,100,105,125,129,141,167,180,198,199,201\\
\end{tabular}
\end{center}

The representatives $\min(x,207-x)$ of the 104 entries exhaust
$0,\ldots,103$ exactly once. Pair $A_i$ with $-A_i$, deleting the
second copy of zero from $-A_8$. Each base has distinct directed
nonzero differences; hence its negative and subsets are Sidon.
The result is fifteen classes of size thirteen and one of size twelve.

At order 208, let
\[
 C=\{0,14,20,29,48,50,51,75,132,137,145,149,190\}.
\]
The second base is $D=5C+177$ modulo 208. The 26 entries of $C,D$
exhaust the residues modulo 26 once each, and $5$ is a unit modulo
208. The eight translates by $26t$, $0\leq t<8$, of each base
give sixteen disjoint strong Sidon sets. These direct certificates
do not require the classification of all 13-point Sidon sets or any
assumption about symmetries of arbitrary extremal partitions.

\part{Free cyclic lifts of rectangle-free graphs}
\section{The order-27 extremal bound used here}
The value $z(27)=147$ is recorded in Collins et al.~\cite[Table 3]{CRWR},
which cites Afzaly and McKay's 2015 personal communication for the later
entries. We cite that published record, not an independently accessed
personal communication. The proof and equality analysis below specialize
Davies's counting argument
\cite[Lemma 2 and Theorem 1]{DaviesZ}.

\begin{lemma}[Known order-$27$ bound and equality degrees]\label{lem:z27}
A $C_4$-free bipartite graph with $27$ vertices in each part has at most
$147$ edges. At equality, each side has exactly $12$ vertices of degree
six and $15$ vertices of degree five.
\end{lemma}
\begin{proof}
Consider a graph with $m=135+a\geq147$ edges. Call a vertex heavy if
its degree is at least six. Let $h,k$ be the numbers of heavy left and
right vertices, with $h\geq k$ after transposition. Both are positive.
Let $H,K$ count incidences with the heavy left and right vertices, and
$X$ count edges between heavy vertices. Then
\[
H\geq\max(6h,5h+a),\qquad K\geq\max(6k,5k+a).
\]
For a right vertex $j$, let $d_j$ be its degree and $x_j$ its number
of heavy left neighbours. A left vertex shares a neighbour with at most
$26$ other left vertices. Thus
\[
26h\geq\sum_jx_j(d_j-1)
\geq4H+X-4(K-5k-a).
\]
For the last inequality, heavy columns contribute at least $5x_j$.
In a column with $d_j<5$, use $x_j\leq4$; the total deficiency is
$\sum_{j\text{ nonheavy}}(5-d_j)=K-5k-a$.
Adding the transposed inequality gives
\begin{equation}\label{eq:heavy-overlap}
X\leq3(h+k)-4a.
\end{equation}
If $h\geq16$, select sixteen heavy left vertices and let $t_j$ count
their incidences in column $j$. Using $t(t-1)\geq6t-12$ for integral
$t$ gives the contradiction
\[
16\cdot15\geq\sum_jt_j(t_j-1)
\geq6(16\cdot6)-12\cdot27=252.
\]
Hence $h\leq15$.

The identity $x(x-1)=6x-12+(x-3)(x-4)$ now gives
\[
h(h-1)\geq6H-324+\sum_j(x_j-3)(x_j-4).
\]
Every remainder is nonnegative for integral $x_j$. On the $k$ heavy
columns set $y_j=3-x_j$. By~\eqref{eq:heavy-overlap},
\[
Y:=\sum_{j\text{ heavy}}y_j=3k-X
\geq D:=4a-3h\geq48-3h>0.
\]
Cauchy--Schwarz and $k\leq h$ give
\[
\sum_{j\text{ heavy}}(y_j^2+y_j)
\geq Y^2/k+Y\geq D^2/h+D.
\]
Insert $H\geq6h+\max(0,a-h)$ and then $a\geq12$. Subtracting
$h(h-1)$, the resulting inequality is
\[
\begin{aligned}
0&\geq36h+6\max(0,12-h)-324+(48-3h)
\phantom{0\geq{}}{}+\frac{(48-3h)^2}{h}-h(h-1)\\
&=3|h-12|+\left(\frac{16}{h}-1\right)(h-12)^2.
\end{aligned}
\]
The right side is positive unless $h=12$. If $a>12$, replacing $D$
by $48-3h$ makes the inequality strict, also a contradiction. Thus
$a=12$, $h=12$ and $m=147$. Equality forces $k=h$ because $D>0$,
and $H=72$. After $h=k=12$, the same argument with the two parts
interchanged gives $K=72$. Every heavy vertex has degree six. The other fifteen
vertices on each side have total degree $75$ and degree at most five,
so all have degree five.
\end{proof}
The explicit template below has $147$ edges. Neither this known
numerical value nor its equality degrees are claimed as new.

\section{Free cyclic actions and local degree profiles}\label{sec:c3}
We now consider a different Ramsey problem. A rectangle-free
\(r\)-colouring of an \(n\times n\) array is a partition of the edges of
\(K_{n,n}\) into \(r\) graphs containing no \(C_4\).
Here a \emph{free cyclic action} means the simultaneous permutation
\[
 (i,x)\longmapsto(i,x+1),\qquad (j,y)\longmapsto(j,y+1),
 \qquad x,y\in\mathbb F_3,
\]
on the two vertex classes, preserving each named colour.
There are nine orbits on each side when \(n=27\).
Our local classification concerns one colour at a time.
It neither constructs a five-colouring of the \(27\times27\) array
nor excludes all such colourings.

Shift-pattern quotient methods were developed by
Liu, Chew and Heule (extended manuscript)~\cite[Section~4.3, Propositions~7--8]{LCH}.
The basic double-entry and scalar-product constraints below
are the order-three instances of their necessary conditions.
The nonzero shift-sum principle is also classical for circulant
bipartite graphs; see Fossorier~\cite[Theorem~2.1]{Fossorier}.
Our purpose is the exact local census at two specified edge
counts, explicit signed certificates, and finite-field obstructions.

For one invariant graph write
\[
 S_{ij}\subseteq\mathbb F_3,\qquad
 (i,x)\sim(j,y)\ \Longleftrightarrow\ y-x\in S_{ij},
 \qquad m_{ij}=|S_{ij}|.
\]
Its \emph{unsigned quotient} is \(M=(m_{ij})\), and its number of
edges is \(3E\), where \(E=\sum_{i,j}m_{ij}\).
Its row and column degree profiles are the sorted nine-tuples of
row sums and column sums.

\begin{lemma}[Basic quotient constraints]\label{lem:c3-basic}
For a \(C_4\)-free invariant graph, every \(m_{ij}\) is \(0,1\), or \(2\).
The positions with value \(2\) form a partial matching.
Distinct quotient rows and distinct quotient columns satisfy
\[
 \sum_jm_{ij}m_{i'j}\le3,\qquad
 \sum_im_{ij}m_{ij'}\le3.                         \tag{C1}
\]
If \(D_j=\sum_im_{ij}\), every quotient row \(u=(u_j)\) satisfies
\[
 \sum_j u_j(D_j-u_j)\le24.                       \tag{C2}
\]
\end{lemma}
\begin{proof}
Three occupied shifts fill a \(3\times3\) block and give a rectangle.
A double block gives one common neighbour to each pair of distinct
physical rows in its row orbit. Two such blocks in the same quotient
row therefore give a rectangle; the column argument is identical.
For distinct row orbits the multiset
\[
 \bigcup_j\{s-t:s\in S_{ij},\ t\in S_{i'j}\}
\]
has no repeated element: a repetition gives two common neighbours to
some pair of physical rows. Its size is the scalar product in (C1),
so it is at most three. Transposition gives the column inequality.
Summing the eight scalar products with a fixed row gives (C2).
These arguments specialize the stated results of~\cite{LCH}.
\end{proof}

\begin{lemma}[Degree bounds near \(E=47\)]\label{lem:c3-degrees}
Suppose \(E\ge47\). Every row and column sum is at most seven,
and at most one row and at most one column has sum seven.
For every set of \(k\) rows, its total sum is at most the \(k\)-th entry
of
\[
 (10,14,19,24,29,35,40,45,50).                    \tag{C3}
\]
The same bounds hold for columns. The sum of \(\binom d2\) over either
degree profile is at most \(117\).
\end{lemma}
\begin{proof}
Initially every sum is at most ten, because there are nine positions
and at most one double.
For a row of sum \(d\), (C2) is at least the number of incidences
from other rows in its occupied columns. Thus the omitted columns
have degree sum at least \(E-d-24\).
A row of sum ten omits no column, a contradiction. A row of sum nine
omits at most one column, of degree at most ten, whereas
\(E-9-24\ge14\). The transpose argument leaves maximum degree eight.

A row of sum eight omits at most two columns, whose degree sum is at
least \(15\). Hence two omitted columns have degrees eight and at
least seven. Their supports have sizes at least seven and six in a
nine-element set; their scalar product is at least four, contradicting
(C1). Thus all degrees are at most seven.

A row of sum seven contains a double: otherwise its two omitted
columns have degree sum at most \(14<E-7-24\).
Its support has size six. If two rows have sum seven, their supports
intersect in exactly three positions, all occupied singly by both.
Their omitted triples are disjoint and their doubles are in the
private parts of their supports. Three such rows are impossible:
their omitted triples would partition the columns, leaving
no private support position for a double.
There are therefore at most two degree-seven rows, and likewise columns.

Suppose two such rows exist. Let \(S,T\) be their omitted triples,
and \(a,b\) the degrees of their double columns, respectively;
the first double lies in \(T\), and the second in \(S\).
Since the sum of squares of each row is nine, (C2) gives
\[
 D(S)\ge E+a-33,\qquad D(T)\ge E+b-33.
\]
But \(D(S)\le14+b\) and \(D(T)\le14+a\).
For \(E\ge48\) the two inequalities contradict one another.
For \(E=47\), equality holds throughout, and the other two columns in
each of \(S,T\) have degree seven. This gives four such columns,
contradicting the bound of two.

For \(k\) selected rows let \(t_j\) be their column sums and \(H\)
their number of doubles. The identity
\[
 \sum_{i<i'}M_i\cdot M_{i'}=\sum_{j=1}^9\binom{t_j}{2}-H
\]
and \(H\le k\) imply
\[
 L(T,9)\le3\binom{k}{2}+k,\quad
 L(T,9)=9\binom{\lfloor T/9\rfloor}{2}
                 +(T\bmod9)\lfloor T/9\rfloor ,
\]
where \(T=\sum_jt_j\). Evaluating the largest integral \(T\) for
\(1\le k\le9\) gives (C3).
Finally the physical graph has at most \(\binom{27}{2}=351\) pairs
of rows sharing a neighbour. Each quotient column of degree \(d\)
represents three physical columns, so
\(3\sum\binom d2\le351\). Transposition finishes the proof.
\end{proof}

The preceding constraints leave the profiles in
Table~\ref{tab:c3-profiles}. Their indices are retained in the
certificates to make every computation traceable.
\begin{table}[ht]
\centering
\caption{Candidate degree profiles before paired exclusions.}\label{tab:c3-profiles}
\begin{tabular}{c@{\qquad}l@{\qquad}l}
Index&\(P_i\), total \(47\)&\(Q_i\), total \(48\)\\\hline
0&\(3,5,5,5,5,5,6,6,7\)&\(4,5,5,5,5,5,6,6,7\)\\
1&\(3,5,5,5,5,6,6,6,6\)&\(4,5,5,5,5,6,6,6,6\)\\
2&\(4,4,5,5,5,5,6,6,7\)&\(5,5,5,5,5,5,5,6,7\)\\
3&\(4,4,5,5,5,6,6,6,6\)&\(5,5,5,5,5,5,6,6,6\)\\
4&\(4,5,5,5,5,5,5,6,7\)&\\
5&\(4,5,5,5,5,5,6,6,6\)&\\
6&\(5,5,5,5,5,5,5,5,7\)&\\
7&\(5,5,5,5,5,5,5,6,6\)&
\end{tabular}
\end{table}

\begin{theorem}[Complete local profile classification]\label{thm:c3-classification}
For \(C_4\)-free graphs with nine free \(C_3\)-orbits on each side
and \(141\) edges, the unordered pairs of row and column degree
profiles, up to transposition, are exactly
\[
 (P_i,P_j),\quad i,j\in\{1,3,5,7\},\quad i\le j,
                    \quad(i,j)\ne(1,1).          \tag{C4}
\]
There are nine such pairs.
For \(144\) edges the pairs, up to transposition, are exactly
\[
 (Q_1,Q_1),\quad(Q_1,Q_3),\quad(Q_3,Q_3).   \tag{C5}
\]
Each pair is realized by an explicit invariant \(C_4\)-free graph.
\end{theorem}
\begin{proof}[Computer-assisted proof]
Enumerate nondecreasing nine-tuples in \(\{0,\ldots,7\}\) with the required
total, at most one seven, the nine upper-tail bounds (C3), and
\(\sum\binom d2\le117\). The finite loops give the eight and four
tuples in Table~\ref{tab:c3-profiles}.

For every unordered pair not in (C4) or (C5), enumerate all unsigned
matrices with those profiles, entries in \(\{0,1,2\}\), a
partial matching of doubles, and all row and column scalar products at
most three. The recursion and its pruning are justified below.
All \(27+7=34\) exclusions exhaust without a leaf.
This proves absence of even an unsigned necessary candidate, and is
independent of the signed-lift search.
Conversely, the twelve literal shift-mask matrices in
Appendix~\ref{app:c3-witnesses} expand to the required graphs.
The verifier checks each edge count, both degree profiles,
the cyclic action, all \(351\) physical row-pair intersections and
all \(351\) physical column-pair intersections.
\end{proof}

\paragraph{Exhaustive recursion and completeness.}
Sort row degrees decreasingly and column degrees increasingly.
A row pattern is a vector in \(\{0,1,2\}^9\) of the required sum,
with at most one double, entries at most the target column sums \(D_j\),
and complete load \(\sum_j u_j(D_j-u_j)\le24\).
The program generates these patterns by a nine-coordinate recursion.
As rows are appended it records residual column sums, columns whose
double is used, and accumulated scalar products of column pairs.
A branch is rejected if a residual is negative, a double repeats,
a pair scalar product exceeds three, or a residual exceeds the number
of unfilled rows plus its unused double allowance.
If \(r\) rows remain, any previous row \(v\) must satisfy
\[
 v\cdot\mathrm{residual}\le3r.
\]
For columns with residuals \(a,b\) and unused-double allowances
\(\alpha,\beta\in\{0,1\}\), future supports have sizes at least
\(\max(0,a-\alpha)\), \(\max(0,b-\beta)\). Their future scalar product
is therefore at least
\[
 \max\{0,\max(0,a-\alpha)+\max(0,b-\beta)-r\}.
\]
Adding this bound to the accumulated product yields another necessary
test against three. Every rejection is necessary for a completion.

For symmetry reduction, among matrices obtainable by permuting
equal-degree rows and equal-degree columns choose one whose row-major
word is lexicographically greatest. Its equal-degree rows are in
decreasing lexicographic order. So are its equal-degree columns:
swapping an inverted adjacent pair increases the word at the first
unequal entry. During recursion this column test is applied only
while the previously chosen entries of the two columns are tied.
Thus at least one representative of every orbit survives both tests
simultaneously; no commuting-sorts assumption is used.

The submitted verifier has no search limit.
It represents sets of candidate row patterns by integer bitsets;
intersections implement exactly the necessary conditions above.
The accumulated products of column pairs are stored in base eight.
Each digit is at most three before a row is appended and the increment
is at most two, so there is no carry between digits. Testing the
four-bit of each digit is therefore exactly the test against three.
It reports failure if an excluded pair has a leaf, if the candidate
profile census is wrong, or if fewer than \(34\) exclusions are checked.
Independent original implementations with the opposite orientation
and a stronger dynamic-programming intersection bound give the same
exclusions. Node counts of the original and consolidated runs are
included in the reproducibility archive; they are diagnostic counts,
not mathematical invariants.

\section{An exact signed criterion over \texorpdfstring{$\mathbb F_3$}{F3}}\label{sec:c3-signed}
For each occupied block set \(x_{ij}\in\mathbb F_3\) equal to its unique
occupied shift if \(m_{ij}=1\), and its unique missing shift if
\(m_{ij}=2\). Labels on empty blocks are set to zero and are not
variables. Then
\[
 \sum_{s\in S_{ij}}s=m_{ij}x_{ij}\quad\hbox{in }\mathbb F_3.        \tag{C6}
\]
All arithmetic in this section is in \(\mathbb F_3\).
The following specializes the classical shift-difference test to
linear equalities and nonzero linear forms.

\begin{theorem}[Exact signed lifting test]\label{thm:c3-signed}
Let \(M\) be any rectangular matrix with entries \(0,1,2\), a
partial matching of doubles, and distinct row scalar products at
most three. Put \(d_{ii'}=\sum_jm_{ij}m_{i'j}\).
For every pair with \(d_{ii'}=3\), impose
\[
 q_{ii'}(x):=\sum_jm_{ij}m_{i'j}(x_{ij}-x_{i'j})=0.              \tag{C7}
\]
If at least two common blocks are single on both rows, take the first
two such columns \(j,k\) and impose
\[
 x_{ij}-x_{i'j}-x_{ik}+x_{i'k}\ne0.                             \tag{C8}
\]
These conditions are necessary and sufficient for the expansion to
be \(C_4\)-free.
Writing their coefficient matrices as \(A,B\), respectively, the
number of assignments is
\[
 \sum_{T\subseteq B}(-1)^{|T|}
  3^{\,N-\operatorname{rank}\left(\begin{smallmatrix}A\\T\end{smallmatrix}\right)},
 \qquad N=|\{(i,j):m_{ij}>0\}|.                                \tag{C9}
\]
The rows of \(B\) are indexed conditions; repeated forms, if any, are
retained separately in inclusion--exclusion.
\end{theorem}
\begin{proof}
Physical rows in a single orbit have at most one common neighbour
exactly when their quotient row contains at most one double.
For distinct row orbits the multiset of shift differences from
Lemma~\ref{lem:c3-basic} has \(d_{ii'}\le3\) elements and must have no
repetition.

Three elements of \(\mathbb F_3\) sum to zero exactly when they are
all distinct or all equal. Their sum is (C7), by (C6).
A double--single overlap contributes two intrinsically distinct
differences, excluding the all-equal case.
For three single--single contributions, (C8) excludes it.
For two single--single contributions, (C8) expresses their distinctness;
a double--single contribution already gives two distinct elements.
The remaining cases have at most one contribution.
Thus every physical row pair has at most one common neighbour,
and no separate column condition is needed.
Inclusion--exclusion over the hyperplanes \(b x=0\), \(b\in B\),
gives (C9).
\end{proof}

\begin{proposition}[A signed obstruction]\label{prop:c3-forbidden}
The unsigned matrix
\[
 F=\begin{pmatrix}
 1&0&1&1&0&0\\0&2&0&0&1&1\\0&0&1&1&1&2\\
 1&1&0&2&1&0\\2&1&1&0&0&1
 \end{pmatrix}
\]
satisfies the double-entry and both scalar-product constraints, but
has no \(C_4\)-free signed lift.
It cannot occur as an exact unsigned submatrix of any such lift.
\end{proposition}
\begin{proof}
There are eighteen occupied blocks, eight saturated row pairs, and one
condition (C8), namely \(b=x_{13}-x_{14}-x_{33}+x_{34}\ne0\).
Expansion gives the identity
\[
 b=q_{14}+q_{15}-q_{23}+q_{24}-q_{25}
                         -q_{34}-q_{35}-q_{45}.
\]
Each term on the right vanishes by (C7), a contradiction.
Equivalently the equality matrix has rank eight, and adjoining \(b\)
does not increase its rank. The verifier checks the displayed identity
coefficient by coefficient.
\end{proof}

\begin{theorem}[Rigidity of one explicit extremal template]\label{thm:c3-rigidity}
Let \(G\) be the mask matrix with rows
\[
\begin{gathered}
\texttt{400100403}\quad\texttt{014004300}\quad\texttt{041000034}\\
\texttt{100403040}\quad\texttt{000022222}\quad\texttt{601020140}\\
\texttt{006121004}\quad\texttt{160024001}\quad\texttt{010620410}.
\end{gathered}                                                     \tag{C10}
\]
A mask digit is \(\sum_{s\in S_{ij}}2^s\).
Let \(M\) be the unsigned matrix of bit counts, and \(z\) its
occupied/missing label vector.
Every \(C_4\)-free signed lift of this fixed \(M\) has the form
\[
 x_{ij}=a_i+b_j+\varepsilon z_{ij}\quad(m_{ij}>0),\qquad
 a_i,b_j\in\mathbb F_3,\quad\varepsilon\in\{1,2\}.                 \tag{C11}
\]
There are \(2\cdot3^{17}=258\,280\,326\) labelled lifts and exactly two
classes modulo independent row- and column-orbit phases.
Simultaneous reversal of the cyclic generator exchanges the classes.
\end{theorem}
\begin{proof}
Direct expansion gives a \(147\)-edge \(C_4\)-free graph.
It has \(41\) occupied blocks. The system in
Theorem~\ref{thm:c3-signed} has thirty equality rows of rank \(23\)
and eight nonzero conditions.

Let \(W\) consist of vectors \(w_{ij}=a_i+b_j\) on occupied blocks.
The eighteen phase generators have rank seventeen.
All equality rows and all nonzero forms annihilate \(W\):
a row phase difference is multiplied by \(d_{ii'}=3\) in (C7),
and cancels in (C8).
The displayed labels satisfy \(Az=0\) and \(bz\ne0\) for every
\(b\in B\), so \(z\notin W\).
Since \(\dim\ker A=41-23=18\), we obtain
\(\ker A=W\oplus\mathbb F_3z\).
All inequalities hold exactly when the coefficient of \(z\) is
nonzero, proving (C11) and the count.
The stated ranks follow by Gaussian elimination in \(\mathbb F_3\).
The entire matrix is generated from (C10) by the supplied verifier,
which also recomputes (C9).
\end{proof}

This theorem concerns the displayed unsigned template and its
specified row and column permutations. It does not classify all
equivariant extremal graphs.
As an additional check, all \(7^6=117\,649\) labelled \(2\times3\)
quotients with proper shift subsets were enumerated.
The signed criterion agreed with direct \(6\times9\) graph expansion
in every case; \(16\,102\) were \(C_4\)-free.
This finite check supplements the proof, rather than replacing it.

\section{Consequences for a hypothetical five-colouring}\label{sec:c3-global}
Suppose a rectangle-free five-colouring of the \(27\times27\) array
has the free colour-preserving action of Section~\ref{sec:c3}.
Lemma~\ref{lem:z27}, with the prior sources credited there, implies that its
colour quotient totals are
\[
 (49,49,49,49,47)\quad\hbox{or}\quad(49,49,49,48,48).             \tag{C12}
\]
Each total is at most \(49\), they sum to \(243\), and each is at least
\(47\). Each colour of total \(49\) has profile \(5^5 6^4\) on both
quotient axes.
Theorem~\ref{thm:c3-classification} implies that all colours have
quotient degrees at most six.

In the first case, let \(k\) count the degree-six extremal colours at
a row orbit. The remaining colour has degree \(27-(20+k)=7-k\).
The four four-element high-degree sets therefore cover every orbit.
Their multiplicity histograms, in the order \(k=0,1,2,3,4\), are
\[
 (0,4,4,0,1),\quad(0,4,3,2,0),\quad
 (0,3,5,1,0),\quad(0,2,7,0,0).                                 \tag{C13}
\]
These correspond to \(P_1,P_3,P_5,P_7\), respectively.
Exclusion of \((P_1,P_1)\) means that the four high-degree sets can
share a common orbit on at most one axis.
In the second case of (C12), each residual colour has one of the
three pairs in (C5). These restrictions are necessary only.

We finally specify the scope of a signed packing reduction.
Fix the four unsigned extremal placements in the first case of (C12),
and assume each is a row and column permutation of (C10).
Apply (C11) to each colour. This uses four \emph{families} of variables,
each having seventeen independent phases and one nonzero
\(\varepsilon\): before common symmetries are factored out, there are
\(68\) ternary phase coordinates and four nonzero choices.
There are not merely four scalar variables.

In a quotient cell two doubles are forbidden.
A double and a singleton from different colours are disjoint exactly
when their missing and occupied labels agree; two singletons are
disjoint exactly when their labels differ.
Impose these linear equalities and nonzero conditions and set
\[
 m_5=3-\sum_{c=1}^{4}m_c.
\]
The residual must have entries \(0,1,2\).
If \(m_5>0\), its label is determined by
\[
 m_5x_5=-\sum_{c=1}^{4}m_cx_c.                                 \tag{C14}
\]
Indeed all three shifts sum to zero, and each occupied-shift sum
is \(m_cx_c\). For \(m_5=0\) the right-hand side vanishes automatically
after disjointness and full occupancy have been checked.
Substitute (C14) into the residual system (C7)--(C8), first checking
its unsigned necessary conditions. This eliminates its labels.
For these fixed placements, signed completion is therefore exactly
a finite system of homogeneous linear equalities and nonzero forms
in the four parameter families.
No exhaustive search over all placements or resolution of the
remaining global Ramsey case is claimed.

\part{Independent finite anti-Ramsey certificates}
\section{The anti-Ramsey partition number on eight points}
\label{sec:anti-ramsey}

Let $r\geq2$ be an integer, let $W$ be a set of $r$ points, and put
$\mathcal P^{\circ}(W)=2^W\setminus\{\varnothing,W\}$.
A colouring of $\mathcal P^{\circ}(W)$ is \emph{rainbow-partition-free}
if every partition of $W$ into at least two nonempty blocks has two
blocks of the same colour.  Define $\operatorname{ar}^{*}(r)$ to be the
\emph{maximum} number of colours used by such a colouring.
This is the convention in Section~3 of Janji\'c, Kam\v{c}ev and
Tukara~\cite{JKT}.  It differs by one from the minimum number of
colours forcing a rainbow partition.

\begin{theorem}\label{thm:anti-eight}
The anti-Ramsey partition number on eight points is
\[
  \operatorname{ar}^{*}(8)=37.
\]
\end{theorem}

The lower bound is the $r=8$ instance of the construction in
\cite[Theorem~1.2]{JKT}; it is not a new construction.
The matching upper certificate in our first version is an independent finite
proof predating Kapre~\cite{Kapre}; it remains valid without the external
general argument. It was proved by complete finite searches.  The representative obstructions
are from \cite[Lemmas~5.1--5.2]{JKT}.
Su~\cite{Su} already uses pair confinement, allowed-domain
propagation with a shared untracked token, singleton integer partitions,
and greedy clique bounds.  Our searches implement and extend that
framework to eight points; these ingredients are not claimed as new.
Su's seven-point result is used only as a regression case.  No assertion
for all $r$ or classification of all extremal eight-point colourings
is made.

\subsection{An exact finite model}

\begin{lemma}\label{lem:anti-triples}
A colouring of $\mathcal P^{\circ}(W)$ is rainbow-partition-free if and
only if it assigns the same colour to complementary sets and has no
rainbow partition into three blocks.
\end{lemma}

\begin{proof}
Necessity follows by considering partitions into two and three blocks.
Conversely, suppose that a rainbow partition with the fewest blocks
has $t\geq4$ blocks.  Take two of its blocks, $A$ and $B$.
Their colours are distinct.  The three-block partition
$A,B,W\setminus(A\cup B)$, together with complement equality, implies
\[
  f(A\cup B)\in\{f(A),f(B)\}.
\]
Merging $A$ and $B$ therefore gives a smaller rainbow partition, a
contradiction.  This is the argument of \cite[Lemma~4.4]{JKT}, with
the distinct-colour hypothesis made explicit.  The displayed implication
is not valid for arbitrary equally coloured disjoint sets.
\end{proof}

Identify subsets with binary masks, set $F=2^r-1$, and represent a
complementary pair by its unique nonzero member that omits the last
point.  The variable set is
\[
  V_r=\{1,\ldots,2^{r-1}-1\},\qquad
  d_i=\min\{|i|,r-|i|\}.
\]
Here $|i|$ is the number of points in mask $i$.
Each three-block partition is represented exactly once by
\begin{equation}\label{eq:anti-triples}
  (i,j,i\cup j),\qquad i,j\in V_r,\quad i<j,\quad i\cap j=\varnothing.
\end{equation}
Indeed, exactly two of its blocks omit the last point; their complement
union is the third block.  Thus there are $127$ variables and $966$
constraints when $r=8$.

For each colour, choose a set of minimum cardinality in that colour,
and use its complementary-pair variable as the representative.
If this variable has weight $r/2$, both complementary sets are minimum
representatives of the same colour.

\begin{lemma}\label{lem:anti-representatives}
Let $A$ and $B$ be minimum representatives of distinct colours, with
$a=|A|\leq b=|B|$.  Then
\begin{align}
 A\cap B=\varnothing&\ \Longrightarrow\ 2a+b\leq r,
       \label{eq:anti-disjoint}\\
 A\subset B&\ \Longrightarrow\ 2a\leq b.
       \label{eq:anti-contained}
\end{align}
If a minimum representative is $\{u,v\}$, then the singletons
$\{u\}$ and $\{v\}$ have the same colour.
\end{lemma}

\begin{proof}
For disjoint $A,B$, their union is proper: otherwise they are
complementary and have the same colour.  The complement of their union
must have one of their colours, so its size is at least $a$.
This gives \eqref{eq:anti-disjoint}.
For $A\subset B$, the difference $B\setminus A$ is nonempty and
forms a three-block partition with $A$ and $W\setminus B$.
The first and third blocks have distinct colours, so the difference
has one of those colours and has size at least $a$.
This gives \eqref{eq:anti-contained}.
Finally, neither singleton in a minimum representative of size two
has its colour.  The partition into those two singletons and their
complement forces the singleton colours to agree.
The first two assertions are the cited representative obstructions;
the last is Su's pair-confinement rule.
\end{proof}

Construct a graph $G_r$ on $V_r$: distinct vertices are adjacent when
\eqref{eq:anti-disjoint} and \eqref{eq:anti-contained} hold for every
combination of their minimum-weight orientations.
Every system of distinct-colour minimum representatives is a clique.
The converse is neither asserted nor used.

\subsection{Domains and complete exhaustion}

Suppose $k$ colours have been selected and labelled $1,\ldots,k$.
Each variable has a domain $D_i\subseteq\{0,1,\ldots,k\}$, where
$0$ means an arbitrary unselected colour.  It is a common token, not
a distinct new colour at each occurrence.  The invariant is that every
actual colouring consistent with the selected representatives remains
in these domains after all of its other colours are mapped to $0$.

For a constraint $(i,j,h)$ in \eqref{eq:anti-triples}, the update
\begin{equation}\label{eq:anti-domain}
 D_i\cap D_j=\varnothing
 \quad\Longrightarrow\quad
 D_h\leftarrow D_h\cap(D_i\cup D_j)
\end{equation}
preserves this invariant.  Disjoint domains imply distinct actual
colours, so the third colour must agree with one of them.
Apply the same rule with the other two choices of target, and iterate
until no queued change remains.  An empty domain rules out a state.
Every strict update removes a domain element, so propagation terminates.

To select a new representative $v$, require $0\in D_v$ and introduce
label $k+1$.  Add this label to every $D_j$ with
$0\in D_j$ and $d_j\geq d_v$, then fix $D_v=\{k+1\}$ and propagate.
To justify the expansion, take any actual colouring in which the
new colour has minimum weight $d_v$.  Every variable of that colour
previously had token $0$ in its domain and has weight at least $d_v$.
Consequently its new projected label is permitted.  All other projected
labels are unchanged.  This argument permits any order of representative
selection.  Starting the propagation queue only at $v$ after expansion
is also sound: any deduction not visited can only leave an enlarged
domain, and cannot remove a valid colouring.

The singleton colours determine an integer partition of $r$.
After permuting the ground set and relabelling colours, its groups can
be consecutive and have nonincreasing sizes.  Enumerate every such
integer partition; there are $22$ for $r=8$.
If there are $g$ groups, begin with $k=g$, domain
$\{0,1,\ldots,g\}$ at every variable, and the prescribed one-element
domain at each singleton variable.  Propagate these assignments.
Candidate representatives are all remaining variables of weight
at least two that still allow $0$.

\begin{proposition}\label{prop:anti-exhaustion}
Let $3\leq r\leq8$ and let $T>r$ be an integer. The following search
is exhaustive for the exclusion of a colouring with at least $T$ colours.  In particular, if it reports no surviving
state for every singleton partition, then
$\operatorname{ar}^{*}(r)<T$.
\end{proposition}

\begin{proof}
Maintain the domains, the selected-colour count $k$, and a candidate
set $P$ restricted to neighbours of every selected representative.
Delete a candidate only if its domain no longer allows $0$.
Any actual completion has one minimum representative per unselected
colour in $P$, and these representatives form a clique of $G_r[P]$.

A proper colouring of a graph into $h$ independent classes gives
a clique upper bound $h$.  The verifier constructs such a colouring
greedily: repeatedly form an independent class, removing the neighbours
of each selected vertex from that class's remaining options.  List
vertices class by class.  If $v_j$ belongs to class $b_j$, every clique
in the prefix through $v_j$ has size at most $b_j$.

Split $P=L\mathbin{\dot\cup}M$ by
$d_v<\lfloor r/2\rfloor$ and $d_v=\lfloor r/2\rfloor$, respectively.
First consider completions selecting no member of $L$.
Colour $G_r[M]$ as above and visit its vertices in reverse list order.
For a visited vertex $v$, select its new colour and recurse on the
preceding prefix intersected with $N(v)$.
Every nonempty clique in $M$ has a last vertex in the list, so exactly
this branch retains all its other vertices.  A prefix can be discarded
when $k+b_j<T$.  If $k+|M|<T$, the entire no-$L$ case can be omitted.

Next consider completions selecting at least one member of $L$.
Colour $G_r[L]$, again visiting its vertices in reverse list order.
At a visited $v$, recurse on
\[
  \bigl(L_{\mathrm{before}\ v}\cup M\bigr)\cap N(v).
\]
Every such clique has a last vertex of $L$, and its remaining vertices
are retained by that branch.  The bound $k+b_j+|M|<T$ discards the
corresponding prefix and all earlier prefixes.  The preliminary bound
$k+|P|<T$ is immediate.

All domain updates and graph restrictions preserve every actual
completion by the preceding invariant and representative lemma.
Induction on the number of remaining candidates therefore shows that
an actual colouring with at least $T$ colours reaches a state with
$k\geq T$.  Every recursive step deletes the selected representative,
so the search is finite.  A reported survivor is only a survivor of
these necessary conditions; its existence alone does not certify an
actual colouring.  Its absence certifies the claimed upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anti-eight}]
For the known lower bound, assign a different colour to each of the
$35$ complementary pairs of four-element sets, using labels $2,\ldots,36$.
Assign colour $1$
to sets of size two or six, and colour $0$ to all remaining nonempty
proper sets.  The five possible sorted block-size patterns of a
three-block partition are
\[
 (1,1,6),\ (1,2,5),\ (1,3,4),\ (2,2,4),\ (2,3,3).
\]
Each has a repeated colour, and complement equality holds.
Lemma~\ref{lem:anti-triples} proves the lower bound $37$.
The independent witness check also enumerates all $4\,139$ nontrivial
partitions of the original eight-point set.

For the upper bound, \texttt{upper\_unanchored.py} implements
Proposition~\ref{prop:anti-exhaustion} with $r=8$ and $T=38$ using
integer arithmetic.  All $22$ singleton partitions terminate with no
survivor; the total is $1\,167\,821$ visited states.
The source regenerates the $127$ variables, $966$ constraints, graph,
and singleton cases.  It reads no recorded log as a proof input and
has no time or node cutoff.  Thus $\operatorname{ar}^{*}(8)<38$.
Together with the lower bound this proves the theorem.
\end{proof}

\subsubsection*{Independent replay and controls}
A second implementation is supplied as \texttt{upper\_independent.py}.
It constructs the incompatibilities directly from the third sets in the representative
proof, propagates triples through a separate constraint queue, and
uses a full-graph reverse order.
It divides the initial cases according to whether a weight-two
representative is present.  In the no-pair case, an explicitly checked
proper $35$-colouring of the graph on all $91$ weight-three and weight-four
variables gives the required bound when applicable.
If a pair representative exists, pair confinement places it inside
a singleton-colour group.  Permutations within each group, and
permutations of equal-sized groups accompanied by colour relabelling,
allow the first two points of one group of each distinct size to be
chosen as the pair.  These anchored cases cover every possibility;
overlap causes no loss.  Thus this replay has an independent finite
justification and does not rely on an unproved symmetry assertion or
an external extremal-set theorem.
This complete replay also has no survivor over the $22$ singleton
partitions, after $804\,960$ visited states.

The separate actual-colouring enumerator checks all colour partitions
on ground sets of sizes two through five, using restricted growth
strings and the original set partitions.  It uses neither representative
selection nor a clique bound.  Its $27\,084$ admissible colour partitions
give $1\,377\,531$ original-partition checks and $71\,886$ domain states
over every possible minimum-representative choice and order.
These are bounded implementation controls, not a replacement for the
eight-point exhaustion.  A deliberate $38$-colour alteration of the
lower witness is rejected, and target $37$ in the upper search has a
relaxation survivor.  No proof-assistant formalization is claimed.

\subsection{The matching consequence}

Let $\operatorname{ar}(n,k,M_s)$ denote the \emph{minimum} number of
colours forcing a rainbow matching of $s$ edges in the complete
$k$-uniform hypergraph on $n$ vertices.  This convention, used in
\cite{JKT}, is one greater than the maximum number avoiding it.

\begin{corollary}\label{cor:anti-matching}
For all sufficiently large integers $s$,
\[
  \operatorname{ar}(7s,7,M_s)=\binom{7s-8}{7}+38.
\]
\end{corollary}

\begin{proof}
Theorem~1.1 of \cite{JKT}, applied with fixed uniformity $k=7$
and $n=7s$, gives
\[
 \operatorname{ar}(7s,7,M_s)-\binom{7s-8}{7}
   =\operatorname{ar}^{*}(8)+1.
\]
Substitute Theorem~\ref{thm:anti-eight}.
\end{proof}

The sufficiently-large condition is inherited from the cited reduction.
The finite eight-point computation supplies neither an explicit threshold
for $s$ nor a verification of the reduction for every finite $s$.

\section{Anti-Ramsey partitions on nine and ten points}
\label{sec:anti-extension}
\begin{theorem}\label{thm:anti-nine-ten}
Under the maximum-avoiding convention of Section~\ref{sec:anti-ramsey},
\[
 \operatorname{ar}^{*}(9)=58,\qquad
 \operatorname{ar}^{*}(10)=128.
\]
Consequently, for sufficiently large $s$ (depending on the uniformity),
\[
 \operatorname{ar}(8s,8,M_s)=\binom{8s-9}{8}+59,\qquad
 \operatorname{ar}(9s,9,M_s)=\binom{9s-10}{9}+129.
\]
Here $\operatorname{ar}$ is the minimum number of colours forcing
a rainbow matching. These identities are independently certified finite
specializations of the external formula discussed in the introduction,
not new unknown exact values or a proof of its general case.
\end{theorem}
The independent upper certificates below use a different, exhaustive finite
method. Their purpose is reproducibility and cross-checking, not a priority
claim for the values.
The lower bounds are the constructions of Janji\'c, Kam\v{c}ev and
Tukara~\cite[Theorems 1.1--1.2]{JKT}, not new lower constructions.
At nine points, distinguish one point. Give the 56 five-sets avoiding
that point private colours and give their complements the same colours.
On the remaining complement pairs, the representative omitting the
distinguished point has size congruent to $\pm1$ or $\pm2$ modulo 5;
use one ordinary colour for each of these two cases.
At ten points, give the 126 complementary five-pairs private colours.
Assign sizes $1,4,6,9$ one colour and sizes $2,3,7,8$ another.
The direct lower-bound programs test all 21,146 and 115,974
nontrivial partitions, respectively. In both cases the counts of
colours are as asserted and there is no rainbow partition.
The last assertions of the theorem then follow from the reduction
of~\cite[Theorem 1.1]{JKT}.

\subsection{Nine-point upper bound}
Choose minimum-cardinality representatives, one per distinct colour.
Write $s,m,a_3,a_4$ for their counts of sizes 1,2,3,4. The singleton
colour classes form a partition $p$ of nine. The pair representatives
lie within the singleton groups (Lemma~\ref{lem:anti-representatives});
their graph has matching number at most three, since four selected
disjoint pairs together with the remaining singleton form a rainbow
partition.

\paragraph{Circular bound.}
Fix a circular ordering of nine points. Enumerate the 27 intervals
of lengths 2,3,4, representing candidate nonsingleton colours.
Incompatible pairs are excluded by Lemma~\ref{lem:anti-representatives}.
Also exclude each disjoint interval subfamily covering all nine
points or all but one point. Any such selected subfamily would
give a rainbow partition, with the uncovered singleton if needed.
Give lengths 2,3,4 weights $0,84,126$.
Include/exclude enumeration of the 27 vertices with these forbidden
pairs and subfamilies gives maximum weight 504; the independent C++
program uses literal disjoint-mask covers and checks the same optimum.
Since a fixed $l$-set is an interval with probability
$9/\binom9l$, averaging gives $a_3+a_4\leq56$.

\paragraph{Pair graph coverage.}
A colouring with at least 59 colours must have $m\geq59-s-56$.
For each group of size $b$ allocate a matching upper bound $\nu$,
where the sum of these bounds is at most three. The Tutte--Berge
formula~\cite{Matching} supplies a vertex set $H$ of size $h$ such that the number
of odd components of $G-H$ is at least $b-2\nu+h$.
Enumerate every $h$ and integer partition of $b-h$ satisfying
that inequality. Complete the components to cliques and join
$H$ completely to them and to itself. The original graph appears,
up to within-group relabelling, among subgraphs of these templates.
Enumerate all edge deletions retaining the required minimum
total count. The complete stream has 11,598,368 records;
a genuine within-group permutation followed by exact adjacency-key
deduplication reduces this to 21,090 graph records. Vertex refinement
labels are used solely to choose permutations, not as isomorphism hashes.

\paragraph{Clique and domain exclusions.}
For each graph, compute maximum matching sizes of all induced subsets
by the recurrence that either leaves a selected vertex unmatched or
matches it with an available neighbour. A high representative $T$
(size three or four) cannot partition itself or its complement
into chosen pairs and at most one singleton per group: all
these colours are distinct from its colour. This condition is tested
by the induced matching sizes separately on each group.
Remove also triples containing a selected pair.
Two disjoint candidate triples cannot coexist if their complement
admits such a low-colour partition. The other pairwise incompatibilities
are those of Lemma~\ref{lem:anti-representatives}.
Use the resulting compatibility graph and a proper-colouring
upper bound on clique size to search for at least $59-s-m$
additional representatives.

For a surviving branch use the domain construction and propagation
in Section~\ref{sec:anti-ramsey}, first fixing the singleton and pair
labels. Since every size-one or size-two minimum colour was selected,
the untracked token is excluded from both weights. On adding a
high representative, refine the token only in domains of weight
at least that representative's weight. Each update is sound by
the distinct-colour and minimum-cardinality arguments already
given. At target size, unselected colours may be merged into a
singleton colour without creating a rainbow partition; hence a
failure after removal of the token excludes that branch.
The two exact domain engines each examine the 21,090 records;
7,054,976 clique nodes leave 59 preliminary passes; 16 initial
domain contradictions and 43 exhaustive domain-search failures
leave zero survivors (25,337 domain nodes).
This proves the nine-point upper bound. The accompanying
algorithm uses only exact masks and integer arithmetic.

\subsection{Ten-point upper bound}
Write $(s,m,a,b,c)$ for the counts of representatives of sizes
$1,2,3,4,5$; each representative of size five corresponds to a
complementary pair. We now describe the necessary constraints used
in the exhaustive search for a colouring with at least 129 colours.

\paragraph{Pair graphs and exact shadow counts.}
Two distinct bipartitions of the same proper nonempty set into
selected representatives cannot occur. Their two colour pairs
are disjoint because each selected colour has only one
representative; the complementary block would have to bear a
colour in both pairs, a contradiction. Consequently the selected
pair graph $G$ (within singleton groups) has no four-cycle.
For a group of size $h$, double-counting common neighbours
gives $\sum_v\binom{d_v}{2}\leq\binom h2$.
Convexity gives the elementary edge caps, strengthened by direct
four-cycle-free enumeration at sizes 6,7,8,9 to
\[
 (0,1,3,4,6,7,9,11,13,17)\quad(h=1,\ldots,10).
\]
Let $K=\binom m2-\sum_v\binom{d_v}{2}$.
Each of these $K$ disjoint pairs of edges gives a different
four-set (otherwise two perfect matchings form a four-cycle).
Let $S_3$ be the upper four-shadow of the selected triples, and
$U_2$ the family of these $K$ edge unions. The selected four-sets,
$S_3$, and $U_2$ are pairwise disjoint: a selected four-set cannot
contain a triple by minimality, nor a disjoint pair union by the
rainbow partition with its complement. Every triple in a disjoint
pair union contains one of its selected pairs, which is forbidden.
Every member of these three families forbids a selected central
half containing it. For the edge union this follows by partitioning
the half into the two pairs and one singleton and using the
complementary half.

Write $\partial(x,k,n)$ for the lower shadow size of the first
$x$ members of the $k$-uniform colex order on $n$ points.
Kruskal--Katona~\cite{KK1,KK2} and complementation imply
\[
\begin{aligned}
 a&\leq120-\partial(m,8,10),\qquad
 b+\partial(a,7,10)+K\leq210,\\
 c&\leq126-\left\lceil
 \tfrac12\partial(b+\partial(a,7,10)+K,6,10)\right\rceil .
\end{aligned}
\]
The selected four- and five-representatives form an intersecting
Sperner family, by the disjointness and nesting laws.
The intersecting Sperner inequality~\cite{Bollobas} gives
$3b+2c\leq252$ and $b\leq84$.

For a fixed triple $T$, at most one chosen disjoint edge $e$ can
have $e\cup T$ as a central half bearing a private selected
colour: the colour of $T$ lies in the disjoint two-colour pairs
associated with any two such edges. Thus $56m$ edge incidences
over all complementary five-pairs leave at most 120 incidences
in selected pairs. Each missing pair removes at most $m$;
the number $L=126-c$ of missing central pairs satisfies
$L\geq56-\lfloor120/m\rfloor$ if $m>0$.
Similarly a fixed four-set extends with at most one selected
singleton representative to a selected central half, so
$s c\leq210$. Finally $U_2$ alone forbids at least
$\lceil\partial(K,6,10)/2\rceil$ central pairs.
If all nonsingleton groups consist of one group of size $h>1$,
write $t=10-h$; then $K\leq\binom h4$, and put
$u=\partial(K,h-4,h)$ when $h\geq5$, otherwise $u=0$.
Among forbidden halves, at least $u$ lie entirely in this group
and $tK$ have exactly one point outside. Counting complementary
pairs yields the additional lower bound on $L$:
$u+tK$ if $t\geq3$, $u+K$ if $t=2$, and
$\max(u,K)$ if $t=1$. All these inequalities are necessary;
no feasible count tuple is treated as a colouring.

\paragraph{Circular profile inequalities.}
In a fixed cyclic order enumerate the ten intervals each of
lengths 2,3,4 and the five complementary length-five pairs.
Apply the representative constraints, checking both orientations
of central pairs. Exclude any completely selected cyclic partition
with at most one singleton, except when two intervals refer to the
same central pair. Two independent exact enumerations using cut
positions and disjoint covers find 190,859 feasible families. For
their interval counts $(q,x,y,z)$ the following rows give the
linear coefficients and right sides:
\[
\begin{array}{rrrr|r}
0&0&5&4&20\\
0&5&5&7&35\\
0&10&5&12&60\\
1&2&1&2&14\\
5&5&0&4&40\\
5&8&5&8&60\\
5&10&10&12&80
\end{array}
\]
Check these seven inequalities literally on every family and
average, replacing $(q,x,y,z)$ by
$(2m/9,a/12,b/21,5c/126)$.
The arithmetic is integral after multiplication by 252.
The finite count scan imposes these necessary conditions,
$s+m+a+b+c\geq129$, and all the shadow inequalities above.
Two scans independently enumerate all 42 singleton partitions
and 360 strata, using binomial expansion and a literal colex
prefix, respectively. They agree on 169 $(p,m)$ keys
and 2,298 exact $K$ cells. Each cell records the least required
triple count $a$, or impossibility.

\paragraph{Graph and triple-family enumeration.}
In the largest singleton group, put a maximum-degree vertex first
and its neighbours in the next positions. Every graph has such a
normalization. Enumerate every residual edge combination, pruning
only actual four-cycles and violations of the maximum degree in that
group. Calculate $K$ exactly and reject impossible profile cells.
Every selected triple is independent in $G$. For an independent
pair $S$, two extension vertices $x,y$ yielding selected triples
$S+x,S+y$ must be in the same singleton group and have no common
neighbour in $G$. Otherwise the two partitions of $S+x+y$ using
the singletons, or of $S+x+y+w$ using a common neighbour $w$,
are bipartitions with disjoint colour pairs. Hence
$3a\leq\sum_S c_G(S)$, where $c_G(S)$ is the largest set of
eligible extension vertices in one group with disjoint neighbourhoods.
Check each $c_G(S)$ by direct submask enumeration.
Then form the conflict graph on all independent triples, putting
an edge between triples with a shared pair and incompatible extension
vertices. Selected triples form an independent family, so any
partition of this graph into cliques bounds their number.

The independent normalized traversals count 15,666,988 graph
leaves, 9,175,668 exact-profile passes and 3,581,817 local-cap
passes. The clique-partition upper bound leaves 194,389 records.
Exact full-adjacency, group-preserving bijection checks reduce these
to 76 representative types. The exact recurrence
$\alpha(P)=\max(\alpha(P\setminus\{v\}),
1+\alpha(P\setminus(\{v\}\cup N(v))))$ excludes 57 types.
The remaining 19 types have the following two forms.

\paragraph{Final structural exclusions.}
One type has $(s,m,a,b,c)=(1,2,0,0,126)$.
For its two selected edges $e,f$, choose a triple $T$ disjoint
from $e\cup f$. Every central pair has a distinct minimum-size-five
colour, and every triple has a minimum-size-one or size-two colour
because $a=0$. In the partitions with blocks
$(e,T,(e\cup T)^c)$ and $(f,T,(f\cup T)^c)$,
avoiding rainbow forces the colour of $T$ to equal both distinct
edge colours, a contradiction.

Each of the other 18 types requires $a\geq34$ and $b\geq80$.
The $b$ selected four-sets form an intersecting family.
By Hilton--Milner~\cite{HiltonMilner}, a nontrivial intersecting
family of four-sets on ten points has at most
$\binom93-\binom53+1=75$ members. Thus the family lies in a full
star of 84 members, missing at most four. A selected triple may
not lie in any selected four-set. If it contains the star centre,
all seven of its four-supersets would be missing, impossible.
Otherwise adding the centre injects the selected triples into
the missing star members. Therefore $a\leq84-b\leq4$,
contrary to $a\geq34$. All possible target profiles are excluded.
This proves the ten-point upper bound and Theorem~\ref{thm:anti-nine-ten}.

\paragraph{Scope.}
Both upper bounds use unconditional minimum-representative
obstructions and exact finite computations. They do not infer
the colour of a union from two equally coloured disjoint blocks.
No assertion of exactness at eleven or more points follows from
these proofs; the general formula presented by Kapre~\cite{Kapre} is
an external result. The accompanying programs for nine and ten points
are included as an English source-data payload; the replay builds
them in a fresh temporary directory from source, and tests the
underlying circular bounds, graph caps, profile scans, and terminal
exclusions. Full graph enumerations may require substantial time.

\section{Reproducibility and research boundaries}\label{sec:repro}
The proofs use exact integer arithmetic and finite-field arithmetic.
They do not use floating-point feasibility decisions. The source archive
contains literal certificates, proof programs, and a driver that terminates
with an error if a reported assertion fails. Instructions and the coverage
of each check are given in Appendix~\ref{app:repro}. A separate complete
archive retains English audit reports, independent implementations, and
replay records. Original inputs with non-English material are identified by
hash in the provenance record and are not included. The mathematical
reproduction needs only the submitted source and no internet connection.
The original Python verifier and the new extension verifier are described
in Appendix~\ref{app:repro}.

An explicit partition or graph is established by direct validation; its
discovery procedure need not be exhaustive. A negative result uses either
a mathematical obstruction or a finite enumeration whose complete domain
and safe pruning rules are stated. No timeout or node limit is interpreted
as a proof of nonexistence.

The classification in Part II is local and assumes the specified action.
It neither excludes every free-$C_3$ five-colouring nor classifies all
automorphism groups. The rigidity theorem concerns exactly the displayed
unsigned template and its row and column permutations. The four-template
reduction is conditional on those placements. There is no claim that every
$147$-edge equivariant graph has that template.

\section*{AI assistance}
AI tools assisted the investigation, the code, the independent computational
cross-checks, and the preparation and revision of the text. The checks
reported here are executable mathematical computations; no proof-assistant
formalization is claimed. Details of the computational workflow are in
\texttt{anc/AI\_USE.txt}.

\appendix
\section{All modular colouring certificates}\label{app:words}
The word in row $n$ assigns a colour to each residue $0,1,\ldots,n-1$.
Allowed digits are $0,\ldots,7$ for $n\leq57$, $0,\ldots,8$ for
$58\leq n\leq73$, $0,\ldots,9$ for $74\leq n\leq80$, and
$0,\ldots,9,\mathrm A$ for $81\leq n\leq99$, and
$0,\ldots,9,\mathrm A,\mathrm B$ for $100\leq n\leq120$, and
$0,\ldots,9,\mathrm A,\mathrm B,\mathrm C$ for $121\leq n\leq130$, and
$0,\ldots,9,\mathrm A,\mathrm B,\mathrm C,\mathrm D$ for $131\leq n\leq154$.
The symbols $\mathrm A,\mathrm B,\mathrm C,\mathrm D$ denote colours eleven
through fourteen. Unused colours are empty. At orders $100$ through $154$, concatenate
the two printed fragments within a row. The text version in
\texttt{anc/data.tsv} is checked against this table. The table retains
the original orders through 154; the two new complete colour-word lists
through 180 and 208 accompany the extension verifier.
\begingroup\renewcommand{\arraystretch}{0.92}
\renewcommand{\scriptsize}{\fontsize{7.3}{8.6}\selectfont}
\newcommand{\cw}[2]{#1 & {\scriptsize\ttfamily #2}\\}
\newcommand{\cww}[3]{#1 & {\scriptsize\ttfamily\shortstack[l]{#2\\#3}}\\[1pt]}
\begin{longtable}{@{}r@{\quad}l@{}}
\textbf{Order}&\textbf{Colour word}\\\midrule\endhead
\cw{1}{0}
\cw{2}{01}
\cw{3}{012}
\cw{4}{0123}
\cw{5}{01234}
\cw{6}{012345}
\cw{7}{0123456}
\cw{8}{01234567}
\cw{9}{001234567}
\cw{10}{0011234567}
\cw{11}{00112234567}
\cw{12}{001122334567}
\cw{13}{0011223344567}
\cw{14}{00112233445567}
\cw{15}{001122334455667}
\cw{16}{0011223344556677}
\cw{17}{00101223344556677}
\cw{18}{001022334455667711}
\cw{19}{0010223234455667711}
\cw{20}{00102232445566337711}
\cw{21}{001022324454566773311}
\cw{22}{0010223244546677553311}
\cw{23}{00102232445466767553311}
\cw{24}{001022324454667677553311}
\cw{25}{0010223024454667677553311}
\cw{26}{00102230244546676335511717}
\cw{27}{001023303445466755226211717}
\cw{28}{0010233034453466755226211717}
\cw{29}{00102330345535664464227211717}
\cw{30}{001023303455356674454226211717}
\cw{31}{0010233034553566754464226211717}
\cw{32}{00102330345535667564474226211717}
\cw{33}{001023303456036655754464227211717}
\cw{34}{0010233034560366557544641171722127}
\cw{35}{00102330345503565227276621161744147}
\cw{36}{001023303455035622725732661161744147}
\cw{37}{0010234055450335362232667271171644147}
\cw{38}{00102330345603766223274424561141755157}
\cw{39}{001023405565074454633436223271121657167}
\cw{40}{0010234056440457733437663226271121655157}
\cw{41}{00102340556506654474033435223271121676177}
\cw{42}{001023405565066533730673115174414722124672}
\cw{43}{0010234055650775332304434115146617622127672}
\cw{44}{00102340563405565622027562116127713373144347}
\cw{45}{001023405565072335370534464116164717422126372}
\cw{46}{0010234055660526573303544347113164717422127652}
\cw{47}{00102340566406233536063744647114155715322127752}
\cw{48}{001023405674052733730443465545113167516622127762}
\cw{49}{0010234055652775447453343670365113106616022127472}
\cw{50}{00102232045211012605517525446407647133436573766137}
\cw{51}{001023405545062115160517633137063762232544247172476}
\cw{52}{0010233034560326531161037142755651703764454122427762}
\cw{53}{00102340556504231151760144541677243373660356722124372}
\cw{54}{001023405544145203363451730767452252307211416671263657}
\cw{55}{0010234055140654335302232776240532511716371275716644647}
\cw{56}{00102340561306727464064733735451357225277024451161352166}
\cw{57}{001047757624106656734553544642310251074327103363726105221}
\cw{58}{0131753634074621326788070083725065841281460535124643528178}
\cw{59}{06464758084623086427318157442114718722025667135763528503033}
\cw{60}{028680486375004374266564458520137211275468241735325876033181}
\cw{61}{0047628753520331474482373784718418685606510306212231125784655}
\cw{62}{04736745520121501656428338170035341350224848717638816786642725}
\cw{63}{040113730087088456381533121621662527570687842255436401756842437}
\cw{64}{0716445736460252857228061837427521758583243350010431718266406831}
\cw{65}{76560121876308536254557743441763287801400251180618728220503343164}
\cw{66}{611512657504124413774142532328630882870136066413805537228705706048}
\cw{67}{1352573055266810815368634611474712738802406850601472527814334200732}
\cw{68}{71614070124122358304720017541365433788713536650856248058214862423076}
\cw{69}{767640236511015505212287124547368403032013448641033756475682881502387}
\cw{70}{4550106143450456006533782582674801384112588357722704121806373663212764}
\cw{71}{31424116378636624838751704472715280505870622715023287638345540610156403}
\cw{72}{065223770681886620245511287250345824316831581516748307170434374375604602}
\cw{73}{0307436516043522543243110021808727120686170150564343885778437662826755814}
\cw{74}{83407099539372845937014066841770215716585316061822959452332623409710168842}
\cw{75}{523428254044187708694706797223001024192451335931609665118150936298383786475}
\cw{76}{8135247757889168506649220403440321269624017385811610073255257363391940899745}
\cw{77}{32817038265466842955346099179128430837941423636057905885171060377109525624214}
\cw{78}{673486033177471207161193254294806369399766500317424063584598040182955228857521}
\cw{79}{0856269490213383156012004591167832522743261936703859043549471557449087178276688}
\cw{80}{30128842185785709156502211968107635578664641733939729913628775409264435480030924}
\cw{81}{227995817880541076789357425640012425A5367A2686039A48631205A09A474A1301133831A2969}
\cw{82}{595960387429AA760191688534040510229051A3A6178945A83448668A27425412737719A033262310}
\cw{83}{586323980570497802651289237514A941386A8765011697AA4305464990241A172364010A32253A857}
\cw{84}{44125566021134259A096745269425428AA6A637768391019743307278A950A12845A183501388007369}
\cw{85}{67536229716123119690075291782733401493705615589879A575A408861862442353A0360A24048AA4A}
\cw{86}{13262756926565548A903A469022A07788A7A76913241800A337597386944018539341161A452845017820}
\cw{87}{9A670AA764593341855A58080038A22761364897A364771614944959123827293051896251301267024508A}
\cw{88}{407420264962556AA5710322186A358021079195345934A8563918A7A4019A5732770649886114A203398786}
\cw{89}{25619A6A474015479014A3833A4757667902438A7236806905A50632951700516319884592391828108742AA2}
\cw{90}{887199280678744A9A6425540848378A70651073468A3321A6766935913007915020229194525062A53A431A11}
\cw{91}{989319470460A5490083A597355A66AA6297347295727018113376461085345602A22681887120A8A0921544213}
\cw{92}{2985058448003562423770407801225338321795AA355741A36291204962A65176849A3647A3110791081A96869A}
\cw{93}{859325A26440861AA314649771928259A29066A605223619874A3370131120701A743A45800470358178996845352}
\cw{94}{531659A472586223A09019931342952108101787002477A84921266556910AA783A03A50194A274644833656387548}
\cw{95}{6649AA48A5A2702523A6897955251A788260A2483736577118654033644340390574296170015109022A14983196183}
\cw{96}{955100123452835A14144301909857A504289238A16696A9034575078A647708386021376721864239316A227A95A467}
\cw{97}{87919434089AA2834161A8504610429A5A77A05652356045090289311072337A635518288423274656827997401667A31}
\cw{98}{63763358A9850477804A63207081493A085728A915072599326595522471A36162A383196694865124741191008A0A4472}
\cw{99}{360354520885489419A282A697265805043A26A7582844A79117346171356A750814948A6A329916A907237025006133719}
\cww{100}{3707549B2709B26A16513163B9B3067126413856038855B22BB3A641A5828119749478468A05A270}{538712AA4992A0B09430}
\cww{101}{641390380A645A400678A38819798361B6505029B813B97B4A2715162113264352B8B674AA503855}{70A9B227214490A374B29}
\cww{102}{29556447342905BA90219162A4B8AAB780766B20B083287291A37A9B115635820751884045003994}{135BA4533623B7A6147681}
\cww{103}{345A39436B60744231B96BA288586603A596377049384B928A1BA0A156597BB13A15500751712028}{04024587A3192217264B689}
\cww{104}{181277388B6B406A9590075307B9711B05016923738A321641B34A26BA7B21A459762A33908A6422}{928183585406A044547B5695}
\cww{105}{71B9B352559741A178134408993AA30048861277683A010760511736B523B8484A894B2907586606}{530A2A4B6A342B2592195267B}
\cww{106}{606BB6547717680A72586329B3594485567A4B488A5781A1A53941901100B92452B96207938A18B6}{43217A993A202034830371652B}
\cww{107}{9763AB5112A390528B8B958322BBAA78B7416710063A624765037390497446090539037661A55275}{498AB8945282162B4141088031A}
\cww{108}{869276A9B03A03A320985650893156B818B0084B33614041311674B27738869A20B29447B4A1836B}{5A0A610597245A1B5A9727942255}
\cww{109}{3622137145B5791009A918289259AA48A3A448413702553635B62A07B834A966B581A88B10705930}{AB06B627810761702427996B435B4}
\cww{110}{2614089AAB0450A27187176824899B60A79295596223A61A8A11752376A91B78485130B0B1853770}{B4350B3545401440AB692B29633638}
\cww{111}{81A63A0468582151674615A730B960B10907A34B92672A104ABB1B411AB960582560B89924358007}{7872329A922837A846B245571435339}
\cww{112}{75A415947A2799279782280445B867A809503663654016B1880B55A36B916702B2A183A9B8B53350}{A14A2076134214397112302A3498BB06}
\cww{113}{8873A4108087342324B0352512A0B975A79656327480338506B2660970363519152259424BB10B16}{0AA41A495B8744B893A9986B72A1A7611}
\cww{114}{64208B5658990200B960241185B1438397067A15089872B5023714B86A01966BA925314715305513}{7A3397AA84B442288A63A4627BB42379A1}
\cww{115}{97185425303846A84725380310112A4A42182B914351743B825830B6AA993A466B9A5694921A38B0}{3724B07B95067706A16B5201057265689B7}
\cww{116}{8842927300213226BB55398B58A6419A857080AA7A97483725B154B66A94695AB277056395A3146B}{26B7193640B433634748120A190250187101}
\cww{117}{BB74550731469A12996B643B8397052203664460319A854AA4528317A812110A076B710862AB2620}{0B21A988584B58514940776339B723859357A}
\cww{118}{600AA77B012758B166933A55A60765209207998B34565271827449241A3879678A123BA3B1439110}{3460AB8989418132270A884253B5B90656B454}
\cww{119}{672043522128B96A0338B3009A6B3546070550B5869127A3166235471B4A037998B313869254A915}{87781474B9BA045727410188B954291A268AA6A}
\cww{120}{8828956538479839A676495B004807A7506911591B8B617022692B0A7281337A3010B3A244BA4121}{940355AB52320514660A63431625771B74542736}
\cww{121}{4C2B1BC225265638523A771331478B24C504A9573217AA45C1A36809884099259B2CC30CBBA8BA16}{8536AB976C85896BA4001909638701B46197C7540}
\cww{122}{799ACC8490457007359B54492862108475260B0A3B2311262164B49315C48BBCB5660BCAA231A640}{53712193705C32A778186AC8C671C39A96AB23C885}
\cww{123}{27609929BB728C83C549AA0843ACC0632A22A1B95B21C73A9C4C445B5173611730656C18234ABA76}{08046805CB2B1647C801945797AB516956883733108}
\cww{124}{95A33214107A80B9696350A19BCA42524C6C904061045119039CB368C87C22398AA32572863574C7}{7902BB8124538CB008BA6B5526C5747148A7A619B1A7}
\cww{125}{499C5894554BBA9B6A831627140C50207829A4470853066C1505CAA62618C732BAC5ACC1311B9500}{2B9341036B4742B39722C678B84C2880A37717A865369}
\cww{126}{109495B98C14A754014651589CAB0C2C395776519A4488B327064AC18206328A84B720605B60072A}{23BA74687C8937857BC35CA1091A39B112263632B5346C}
\cww{127}{8BA65203266053103292C042A91371A3316197CC299652C86196B0454184CAC9646783884B7C85B3}{AB51A85A7209774CA0423B55A7983098B4B750B207C1146}
\cww{128}{57544104822150818809579BC553966849C12A4B93342C319BBA3A584C477C65A4703099B6C4C61C}{31860BA93AAB802A63267670120265A8750972AB37B2811C}
\cww{129}{9654C687C19259A4C9848A63551B9A32C300176396B5327B0526C6BB451014371C24803A11302B88}{B9C8A4B373ACC1A9B92760892066074A10A52448B7875A527}
\cww{130}{514037645571070A8180420A415A51B759488295B686648C09770341B43C3B67B00256B9346CA927}{2BAC59723C213A99693BC31815AA4A7286B2A8B3C0CC189C62}
\cww{131}{65898C3060730947DB613670311A7A600BB6CBC446AAB545CAD2DA2921084994C02B35C0255C4892}{51B26A79BC7951833149DD028D3BD771A8D6423CA31572488D1}
\cww{132}{3BA161937B74544DBA81281A366CA8620804CA225461CAD8264232C076D0B958D04308995DAC4B90}{7363928052A7D1149714BC5BCC18D7257BBD67953309CD5013A5}
\cww{133}{4929049CD23887199C2C7D0B41C442007A627C5A467215B2D858335AB98AD6ADA68DD38439A18454}{5B329DB101C611C5D47087903262B53CB01B053A6136B6C577A60}
\cww{134}{55440830708223377211A8A08A513B0138C5235997C54BB0296D6B7CB680DA52D9C04AA9D924B0DD}{A71346A4B8B62CBD284617634121CB9C535D0DC3D16619AC589747}
\cww{135}{22A18389452379708A3769A2544C0B264523A7D8D998835642C04B0C14D141B076DB7BB0C596A277}{ACB11D86B313A8529CD190A169680DCC6457B3CD1C00455B3A5D32D}
\cww{136}{A8816A64A8193BAA72443591B4A95286183025022C65D3977803C963ADB475665BBC4108D2056DD1}{B78701B57ABA50C0142300DCD63CC9735AD9B9D41D464272C39C8217}
\cww{137}{A884C00ABAC9785D91136BB76B3B786DA0C4A0CC7621A262353C47012B46331D94AB42051D9224B4}{D9AC0139D018A8161A783D540385535277C975466C7D9B962805DBD52}
\cww{138}{78A46A083239658C3203AD55413B24596C27574A3AD92A2DC2C69485B9091A1004897DC4A0C751DD}{0D114D94B6B822BC59D66C73CB03318851C620B73B1541A776BD768A08}
\cww{139}{50A558C1C068D064A4D15D0B6639C0BC031DA4C812BA61992C4469077D927875D8346D72375BC688}{3BAABD254B3933752589215700B48911CA64C2AB2B783DADC14961032A7}
\cww{140}{8924149776C78669793205DD12245CA0501DC70D9447BCB99C5500D7362AB43B31C3496818D5D2CD}{8A67953B0A6AA1833D7BB52D0BA86B42857A56C1B34C21CA19106A048832}
\cww{141}{0500CA706DB78A2C22A804824DB180BD3592C39960C6759732C60B7CB17C09396805155124DA0876}{6A44725436A9B79D58B8B3119DA14AAB2DD42CD1C4833D1C15363B57A6489}
\cww{142}{51398329491CCB7C8C58D420075709A63B71379B51D545C615B0414253B9DD613A91740B482D65A3}{0B099BBA0AC07762D69C82120AD7A848D5CB663DA06D624CA73418A13C2288}
\cww{143}{496786ACC6618595120CA3B6D73C7D751C02C55B752CD116764403D1318299B1A869AB907C326B05}{0BD05D49833895CB4B340D3942ACBA0734A486D480D5D02A2B721AA18781229}
\cww{144}{6BADC02C9433052503094B4C89A9D20528107526B722581B4C8C7A7C838093AD46300AD112677BB5}{5B47548BA13D916BDD668A7085D9DA92419C14383A191567D1C2A2036CC7B463}
\cww{145}{2791279C707AC139C355923D600D41C1901D5DDA92B726468B3342445364818AB83B397411D29289}{1D76881B665408C10635AD7B540DACAB5BACCB092AB507C0C0D7846536223A84A}
\cww{146}{C3234C09485102916412458084AC09D07B8037B7DA23CCB697755735CA615DBBD664D826575191AC}{6741B29580ADAD1B43B9A242DC607DB9531193AA4006A3D41B508632C882289C37}
\cww{147}{039AA3A9BCD43213259D9DA6B0A0C860766108199429CDD451C8567171D3B8D81D223686B472C6CA}{289347627409AC51C2650B524C8448860A37B4B335B57AD17401507CD9553BA1B20}
\cww{148}{BB0A08B15261CB3449CDA9ACD4A4320A472CD11B10C5CD120D29DA05252199647A385787D6139CAA}{776DBC25B92D33603167884365B942559781368A57C49B853004C0BD780126766483}
\cww{149}{7909121608395A872842D2575B79C6A2D80A16698B61A38C168494D0C091D836025AD94299103460}{7B4C14CA17200C567D4386BBC5347CD6D77DAC8384B554ABAAB12217D53B52C03B533}
\cww{150}{48C41C3D07986D0454A3C3BA3887678A65D977694028CBBD40DD269505CA171C80242A9875279602}{BA6266D3ACA31C8099305D119795D9542A85B342617B431B74CDBA35521021BC0B3168}
\cww{151}{C844B0949928867105B21609AD4A4575577285CD4B6A183B5007D06564737AD0C374A6C906335966}{59BB2B14D7D809B8DDC29721231BD43AD58B116ACA37915C2D389A8C8CC220A13462301}
\cww{152}{152C9452126387027661635A94030D32BD78403920C2D14B5ADB5C11826151D4AB504A34003C8C95}{2BC989DA10790DD8DAC32B7A76A94601B7A2975968B4C364C58819D8C86B34C7B3AB77A5}
\cww{153}{0C3CCBD0C8454D8788B9757CB1D28C59DB79A244C301B364D1068A47D18200B577055A669659A2A4}{292364075058B7B3C3049135CA2234678DC26BD261833A2C69DA35BA11091D4A8DA171B69}
\cww{154}{530A871A46D7212D9D2776641B982B50783237A73880052CA93C61894348B84991163DBA4D029A54}{59C95AA22047CB5713AB656ADA6BB33158DC6824BC060B7B0CC442697D0935CD101C8C1DD5}
\end{longtable}

\endgroup
At orders $155$ through $180$, the next table uses colours
$0,\ldots,9,\mathrm A,\ldots,\mathrm E$ (at most fifteen).
At orders $181$ through $208$, it also permits $\mathrm F$
(at most sixteen). Concatenate the three fragments in every row.
\begingroup\renewcommand{\arraystretch}{0.92}
\renewcommand{\scriptsize}{\fontsize{7.3}{8.6}\selectfont}
\newcommand{\cwx}[4]{#1 & {\scriptsize\ttfamily\shortstack[l]{#2\\#3\\#4}}\\[1pt]}
\begin{longtable}{@{}r@{\quad}l@{}}
\textbf{Order}&\textbf{Colour word (continued)}\\\midrule\endhead
\cwx{155}{500105A52A9536AE37A275DBCC02E73611216B63B5647BA48B386ECDD13A84722327C74C}{6708CB09C497ADEE24B90833438D80D7819DC15D058BEAA30C51944049E91E8925ED26E1}{69CABB41D62}
\cwx{156}{1125C1641909223602752A1A334713863B2B445824974C3C556935A85040667A46B96151}{778B57CA7262889C680B837399A0791C9484AAB18A20A595BBC29B31B6A6CC03AC42C7B7}{0014B05308C8}
\cwx{157}{069C63ACB883725707AE6118A5B712D45220D098712D6EE8708E9A84875B4BE3DBED3C3C}{BBE6E4599C27D4155B1956219A3A533C98016BCD4437C0E667D5849C460B4AB7DD15ECA3}{82400AA39A692}
\cwx{158}{9127A3835AA95375BA79A2B99B445A1DB94E023C8381B32061660037D54BA801631BEC4E}{C116DA965950B607CC0D227DC6E43CEE768809C817B498ED232A173ED45D4140C8455D20}{E687786592CE2D}
\cwx{159}{3A41A4A9284906B6A8B14BE8D67A97B68A9B92331742CB7165C3A5C7D7B3940D08A14D4E}{896E7BE1E195525C2C84E985146770E50DC3A22C3BCB3EED0249D8052C0317301267C265}{86D03D59E6185D0}
\cwx{160}{AADA03E4D55B9D950175A724435168A4BBEB14A0E66C5E561286B830046279B0CCAC20B1}{A77D6A672397C941107385C1DDBD31C2B88E7B783458D502218496D2EECE42D3C99A8C89}{4069E613329057E3}
\cwx{161}{63DA486AB8B1248458B4400D2CC5C3073029B4212CB5687819E3E21AA547593AC5DD496B}{922CE30654ACD3731CEB69B409058E70676DE7969A11C188C667E5D598250B771DBD7208}{3E4123AEADEA0931B}
\cwx{162}{4A44BB05E1AB51A11085E84C684E7D2E4E09789B2774DCA1326E8B5B559913C2B932B221}{63C65D765C8E0C5C1A86A90885EDB2407C693933AA24D09A40900274D73E873D6C1D3D2B}{67BA1663CE90518D7A}
\cwx{163}{A50ADA748C911921260B51A8586224A7E2C73146567037A61C4699B1D29A347C424C8105}{2D32C363B806BE3CD07A7DDBD6BC1A45C7C815E7D38E588A95B892671B5503BB009E9D6E}{30408EC944BD2EEAE93}
\cwx{164}{12202675CBB3A267677BA233A430844958621BA28A749457B5C3C4B0571685C7439BCE73}{5DACC13C9A0D09131DBD14D3A3E58649848559E99201E66E2DB60C25300110882A4152E8}{7DE07D691E6086D8AE74}
\cwx{165}{5090A2A5687530B12DC2207CEA05EC66C6151B3B6798641C23ED3318DAB16AD77D7262C4}{C7859702D34AE4429EBC27BE88E8373D0D8965813E40BA0035ACD38CA99A9484E1E95769}{24A01CB1146BDE49DB55B}
\cwx{166}{B358B702AC1822C72080968803B15129490755B3A5CBB8E59ACB2483E1EE26C435C15770}{D2DECC81DE7D96645254B918E361331AA6A314003B616D9637A848529A0D41049A579307}{47D274A4ED260ED996C876}
\cwx{167}{9A34A9A5B817A4B0A33437057AB2636B011B4056651291625CAA5C23770818832521ABB5}{71CC03E29E93BCDD69440C40387EB99D0806217673257241872CD8CEE4D690894DC1C7E9}{638E294E855410E8D65DED6}
\cwx{168}{B5A4763448A83BB6B5874559B940D70698566A0A51B817A9677C1C62C928CA78802073CA}{390D89913184DD4A109AA24295E05D21AEE353A6C16032E00464E7D2714301157508E382}{5412268619E493652337972A}
\cwx{169}{ABB3A69B0369745BA7B06753082476BAC3CC4BA9127DCDD944840D248DC3583168202C01}{1EE755AED957B750A890104DE313607724A281522CA88589D4E0ED6AB624EC15E1816269}{3965018371C7DE933C5294E69}
\cwx{170}{9475AABA397A3B3B6DB4A9033068841A562279B59ABC99638612B8290667520E8C34BAD7}{40AD710204C5628D1CBC082E8D9E506DE0175C59C55232D38DD16C7791A453B818E6CE48}{41354E9023C121D71EE44706E7}
\cwx{171}{E08353399C13A7B86CB52985BD423D225663261D17A026D9C37DEE909C164344AAD24B89}{67D930A639E504E003774072E28B107EAD48ECCA1AD275455BBE0596A78EA41B74AC315C}{114885180C069218CBE56CDDB2B}
\cwx{172}{924557706CB0C5288A0E5717CED0028AE5BE3158089E3D8A972D9722DA67A2432B464B6B}{085AB06109CC25835446617DA1D4399B1C4606DDC1139BD4AC2049198C2C9B863E8633EB}{76B3523A575A7A194BA17018EE34}
\cwx{173}{DCB3D78A55339AB06E9970A3C5E263BE26E1987BDB244767D032484AA1E358228250C7B0}{136B4D84E7843BED916A5D6AC69413295D270A00A71C3886A6012E5456609C95AB3C40C9}{140D7C1825BBE4298B11778A5E19D}
\cwx{174}{248E32761D90225255D699648A85BC180BA560AEE5380B720607BD1BED6368E3AD206CE4}{598052ACB581AC6359D23670E81334344E788759B94AE091AB471BCC4291A631716AC0AD}{E7279C2BC317DC5489143BDA490BD7}
\cwx{175}{D7EAB3B68647734D4D75C42D4CDC5EA855BAE095B98A6198D5C5620D98482C1BE0AB699C}{140E950B3E478E0BBC3AACA72D75E63A1B6DCA929A26874B0981CD7133576A0209508263}{E13737C23E62419316822015448101B}
\cwx{176}{159D0D869791B817842AC16125322464A68945D7378DA09D235CE91AB5BE1C29305C5C3B}{91D8990B80638582011B9EC3B420877262EC4A7336E3070AE734E69AC40CBB18D57B56CB}{E6EA3E7C244DD4667BA5A8D5AA421D00}
\cwx{177}{695C52BB00493715179390B107DC3E64561C843A9EA61ECA740E8C9C0887A3D3099115A4}{82328A4A19218ED4C75372D654BACB72CDB851C6DAD1668B4E41AA223B560406B5B2A026}{CE5D83480E7359BD980DE9632D7EBE277}
\cwx{178}{CDD80E9424057C953C38C65D3403018257A6B0678ADA955611C52A5EB70C6C04A022AC68}{99B077328DB2CC9BBDCE91D8535146E842D29E74C2512109346B7A1769BEB844700E43B4}{DA61D7D15B133BE7988A166239EA3EE8AA}
\cwx{179}{C8E2D93323ADE7975D0BE69EE494704719359D203A04BB50CD884E7BC240A0E721CC9557}{4A18A2AE11A697366BA772687B00CB3B90B56448DD036D1B153EA6C599CD14AA51B213C8}{42806516585CD87DA1C4686DEB23228E3C9}
\cwx{180}{046A5059EE55C712E3D81311B57B372AE5EA107B6165AA66D823A4E92422C68C483BA6AB}{218C7276BB77E934B0A53033D79D094CB7BC329D8387CC88A540C1B64144E85E150DC8CD}{435E9498DD99B601D2C70200A96A261ED9DE}
\cwx{181}{FECA8DA774295DE21E26B09A8BDCEA95481708026CBE3B43E12881393A4A9C4B20D38A1C}{53818107D2B1E6E46BB3EEC50CA065A56B537487D9E5DAD54C1D7CC97378C1CD89629576}{4D2E290541493324D31706A6500B9B662B7A0}
\cwx{182}{66CEEB4F9D6233086A65C3445188094CFCCF4F0A1B83005E935981A4267E621064A39B37}{FDEC4AEAAC930DA360C77DFFA5E8C7322197B74D2554099185DEDDE5E1B0A92114F82489}{0B5376F730175B28A26ECFD5BFBBD821CB271D}
\cwx{183}{90FC5CA09C643796A3630944CA9D76B2030CA37F8653E62699F118E03ED10A1CD3CB1AF7}{548A7B4741A55FBAE8790141EB48D6734E707AAC226F14CC21B2DE4F92BE8356B895852B}{33D9BD68A1252D956E7845F818BBD007D25FE02}
\cwx{184}{08876448F5697C6DF4E4EB419907559867A0D7E85F5FC52AA1066A970B1E0F96868D63BB}{2177BA01C2F18A7979E74CC3200CB12D3829B0A0AF05DD4311DC23E493AC1B1B816EE542}{2ED34F5A4BD2C2C927FF6533FE4586B5CE3D3DA3}
\cwx{185}{84C0489F176F8731C48E0CF74F00E2906A9EED1BB66554E01A91F8283DB979114306FE86}{BACB2F7587E135D5282D57F0A07F713C5A75D09E894ACD421633B5B9F1A0AD3B832C6774}{4993FCCB842B0C22D65DE2CA6E315AD453DBA62E6}
\cwx{186}{FE9E10C162DAEE874491459DD132FA2C4CB138CE95176EA278897A748CDF3AD586A7E470}{361A3B114B5B2621CF835EF8F01D073CBFF965580548CC023EB3D5DA029DF84067FB3699}{86B659DCE2BC497B6F561270B2A005A4A3730DE924}
\cwx{187}{AD88CF42427150DF173954421DA0A0C4C09D0A667116BE2307D21322B689F4EBFE2C4F5B}{6C68BAA9E593649798CEBEFAFD986857284F8BBA97D7A4E5D3FEAF5E897A33203C6123FA}{700677B1C81D5D1B1BC035548260EC14063535ED99C}
\cwx{188}{41BB1394014A376BC00DDEAD6568E0E09E9074CF977264CFA4752B22A8FC8C4703C749BE}{54189CF0B23DB2B36992FE50AA0285105B267AD11CCFBC7479F1F18F8165DE866375DEB5}{643A33B9ED9D5612D658AF45098DE1A32CA3A27883EF}
\cwx{189}{A262841A0D4C6C19FA4DCA3E47104A18B56188025BFE94CA22D8A0497FCFF25C64BAB67C}{738E760792CE30C309F384EF592E812D12FD386176F926D67ABA57D43EEDE6851B9C33BD}{58FEA43199074A90B51065F2BDC5BE80D7D5C1B059373}
\cwx{190}{AC2C2BF5B12DD803F408515F766F5322600248B3B9E47D20EDEBF74FD6845A1702D86A6C}{06DA99BAC908A6129F49E4CBD3D3AE4A03CC912E519404E677E4233711359A2A8F56C31F}{CFAE65EC7954B0613C97B7D17CB88ABD819B7038E58F5D}
\cwx{191}{00C332EA3C25194530FA246971FFCF69C3AB68D0B28F1A1140F4D315B27B388A8C97E0F3}{063258D57C6CED29A20AE174CBB165DD9D931096F32DF4E1B43A7A97EB8B7A051D9AE47C}{7EA27BF595C644E1D84556B96F5C874DBE8C6D8E06EF228}
\cwx{192}{0BAA1A6CE8B31CBB2B7DF9C42DCC3C8E0AD53EDD4D9F1BE64FEE5EA02CF750FF6FB13D08}{610070C24E19721181D35F2A832292E4603B9433A3F5714CA544B406825DB655C517936E}{C766D628A47FD877E739B580E988F84AC691FA99095BD7A2}
\cwx{193}{C97FEF7608A95C05236C2F413B0FE276A3F3EABD03BBA5EDD2C5CC3146DF26D4C2E0215E}{A68B35669A8B155AD1B9869875AB4AB93F87739A8B44719A48C7302C0E6F40DF4631EE7E}{0FFC789912F98C1D18450CD29136D0E41072E7B8A245DCD5B}
\cwx{194}{0CE4E118403B2DBE658597ABAEF40F380BCFA3DAE374AFB75FD150ED940790561A295AE5}{4010D3F2FC417819AE2BB4E462EC6C33A62190F9C47A7B5898CD62D1A29ED81F8C1568D9}{57DF372CFB625B274380B78C76232F1D0DE635A3B8C0996C64}
\cwx{195}{039B80AA71953ABED7768E3AFC6AD1F1CD9545794FAB03EDE5532561EE2FE084B1290117}{5C6A6D59D035698A9728F8CD7F4F490CEAC22B0EFF843DAD20FD389B1A58C3B6BC688E2C}{BCD67FB3A24D148CC657E740205712617FB5614BE0944293310}
\cwx{196}{0D23328BCA25B13198AA063EC8C1735A81D41A34557E446F71B3A882B998F6D81D469FBD}{0402FAC6645DFD79E6074EFFE185ABBA0342AD39B910228EB64049FBD2095C92BCDDF6CC}{E7F93B200A31107E5095CE17358C8A724EECD575F16E8FC67769}
\cwx{197}{045598372D48F38FD9DC7B76A9619B24A1E486F58D94514B4A0958E1D06B1B687AFF50C9}{2256EE52A82B7E34C317B2CE8FB37064A3F9B4CB6F3A02AD66EDAA148D772F0E393E8596}{0D182C3C9DC150D7E0C692CA319E12EF3F451570B70C5AFB01DDC}
\cwx{198}{04E153FB92F0EC0F08577C7B3A9ED4BCAD540AA62F21CD95E5929510DE3EA66C89160781}{256F7B0BB94C3C02C3E573F9D288C69DB731A78648780DFF4F3B2165C3425DC822EA7A94}{51D6D1A1D9856B62EE4019E8F09ADE7F38331C4B48A4B6DFB715A0}
\cwx{199}{0C59D632D4E0643770D951E780F03CEE51F453426C9937C36692FAD4C7568540EDFF1183}{918C07586AC79522EB42AA180F44BBD39CBCA49025F3BF887551FC8A6C415EABFECED2BD}{E1698233F5137A6A81621B7BDE702FD73A428A296B861BA7E9DD49B}
\cwx{200}{08405184A14B635709CCBE2AAED22749B8F5C8CDF50372C25F19516295B25870641ADD8F}{3BBFE3345A89C6D9DEC61043D36C2A6273A6836941752BEE9C088CF0056B9AD7EAEFD721}{50E07D3B7340B7907A524638FFAD199DC11678ABE4FBFCE43261F14E}
\cwx{201}{A905F45328A23AF7FC2848B0AA945601A08B38C06D9BEB407B9531ECF922B5C72ADB65D9}{018499535A18DC2C373EDD2CBE3CE1A1A8F4A406D310E116EFF694F70F05669778C371E8}{83B5DCDB6D7292CFE5087DA656F715024E3B144FC428B9EE64737D162}
\cwx{202}{8B10542C10841CEAEDA2F05CB55CD214C18C994F2144356E675898F76AEF54AA82FBDBD1}{F20FB51B80C487493F117976B30C092E21945B533D1B65A6E2A9379D20D3F9F9D0A8867D}{C845DABA754C4716630D6BBEA3E630FE779E72D08FC8CE36A23E067239}
\cwx{203}{4E7529A6E6A9106812FA5955D0CB45F63256B8401EBC568B23D32F42726A99389E88EBD0}{BE37BC0577E9F4D0308160F94C2DA8A8BC3C83EDE7F2115CC60BA7C0710AF3D1F6DF6E79}{C25B41014D5DD81ABED97F447498933AA7B562357CB21C846DCA40129A3}
\cwx{204}{01C0032E8DFCF3A2AE8AEB8B06D670944F86380307816416ACB45C137AA5BCFB1729DB8E}{A74CE4D4BBC50BFEA4283132513389CD7C7C57493E426E216159A7D319570118AE03D68A}{9096DFB561202FFD7A23D4D8FA59C24990BD664F987522ECEB69F57EFB55}
\cwx{205}{4FF42012597AB5505D902BDA4C22C41DACABF8EE50806C9334A7782BCFC866939B68E908}{7FCE147D7415932790886120A794FCB3A360E932011F6D8F51E25E1EDA762FDE12C617BB}{75DBADEA93B5308D645439E286E4C65BC34A6793F5A3E00CD141A7CDD8B8B}
\cwx{206}{C965399ACBCC983CDA51173AA618B0E3E803CAEB9F39FDA1C52F90B1832D9892B14EE47A}{D88F9812E47654512A33A3DE5A12EC2D6920667D8DD6B0DC7244A07794B83F0FB30D7F86}{E06EC74D25E6384B05C6B65841FF1A7CBBE6B45F1A92124570070CF2745FD5}
\cwx{207}{EB35A3F9FF7A58D86CD366B1D4AF8A5827960E10F0AAE095D7B43249B20C7D2213F76D55}{07CC6CFAD2F01489A24950D7199AE2F54E3FB8806C14853B89501E3CBED7DD6144C76E20}{33C6D13A85325A6C481FBB1E10F1786394B9EB5C0A772CD79C94B6EE8E2B42A}
\cwx{208}{0837F8B31DC8DF038EE30A7677194089C42ED9E8149FF41B07002A519AD53FEAF925A885}{2C10113B62ABE648FB8A36B9963D21224C73BCF7598C9B47CAA74E32335D04CD806A9DAC}{50DBB05F43446E15DE917BAEBD61ECC16854557F26EFA20CBFCE72FDD2796566}
\end{longtable}
\endgroup
\clearpage
\section{Signed local witnesses}\label{app:c3-witnesses}
Each entry gives nine successive rows of a mask matrix, grouped three at a time. A digit encodes its occupied shift set by bit positions 0, 1, and 2; its value is the sum of the corresponding powers of two. The first column gives (E) and the unordered profile indices from Table~\ref{tab:c3-profiles}.
\begin{longtable}{c@{\quad}l}
\(E;i,j\)&Mask rows\\\hline\endhead
47;1,3 & {\small\ttfamily 001160011 010111600 110402003}\\
 & {\small\ttfamily 601400420 006004401 010000134}\\
 & {\small\ttfamily 011204040 100025020 000010101}\\
\noalign{\smallskip}
47;1,5 & {\small\ttfamily 000116011 006120104 110060410}\\
 & {\small\ttfamily 161004004 010404300 011100060}\\
 & {\small\ttfamily 100000143 102002220 000140002}\\
\noalign{\smallskip}
47;1,7 & {\small\ttfamily 000011611 001601024 110161000}\\
 & {\small\ttfamily 123004400 012010006 060100220}\\
 & {\small\ttfamily 104010060 600100404 000001042}\\
\noalign{\smallskip}
47;3,3 & {\small\ttfamily 001160011 010111600 106004401}\\
 & {\small\ttfamily 110000134 010402003 011204040}\\
 & {\small\ttfamily 100043040 001400420 100020202}\\
\noalign{\smallskip}
47;3,5 & {\small\ttfamily 000116011 006120104 110011300}\\
 & {\small\ttfamily 141020050 010300440 062001001}\\
 & {\small\ttfamily 100000425 001002120 100140002}\\
\noalign{\smallskip}
47;3,7 & {\small\ttfamily 000011611 001601024 110161000}\\
 & {\small\ttfamily 123004400 012010006 060100220}\\
 & {\small\ttfamily 104010060 100002014 100200101}\\
\noalign{\smallskip}
47;5,5 & {\small\ttfamily 000116011 006120104 110011300}\\
 & {\small\ttfamily 010300440 062001001 100000425}\\
 & {\small\ttfamily 101020050 120140002 001002120}\\
\noalign{\smallskip}
47;5,7 & {\small\ttfamily 000011611 001601042 110161000}\\
 & {\small\ttfamily 014010006 013004400 060100440}\\
 & {\small\ttfamily 102010060 600100202 100004012}\\
\noalign{\smallskip}
47;7,7 & {\small\ttfamily 000011611 001601024 010161000}\\
 & {\small\ttfamily 012010006 060100220 101020050}\\
 & {\small\ttfamily 106001100 110004021 600200101}\\
\noalign{\smallskip}
48;1,1 & {\small\ttfamily 001160011 011601100 110040604}\\
 & {\small\ttfamily 140013010 001002442 061000024}\\
 & {\small\ttfamily 100100160 100404003 001014200}\\
\noalign{\smallskip}
48;1,3 & {\small\ttfamily 000116011 011160100 106100042}\\
 & {\small\ttfamily 620101400 001002602 010200441}\\
 & {\small\ttfamily 061004040 100040430 100020005}\\
\noalign{\smallskip}
48;3,3 & {\small\ttfamily 000116011 011160100 106100024}\\
 & {\small\ttfamily 001004604 010400221 061002020}\\
 & {\small\ttfamily 100020250 140040003 600101200}\\
\noalign{\smallskip}
\end{longtable}

\clearpage
\section{Reproduction from the submitted source}\label{app:repro}
Unpack the submission ZIP in an empty directory. Compile with ordinary
pdfLaTeX packages; no shell escape or external figure generation is used:
\begin{verbatim}
pdflatex -interaction=nonstopmode -halt-on-error main.tex
pdflatex -interaction=nonstopmode -halt-on-error main.tex
\end{verbatim}
The bibliography is typeset from \texttt{references.tex}; the matching
\texttt{references.bib} is supplied for reuse. A BibTeX run is not needed.

The original finite computations in the proofs are reproduced with Python 3.10 or
later and its standard library alone:
\begin{verbatim}
python3 -I -S anc/verify.py
\end{verbatim}
This entry point starts every enumeration afresh, validates the printed
certificates, recomputes the finite-field ranks and compares independent
implementations. It requires no C/C++ compiler, Node.js, SageMath,
third-party Python package, solver, network or precompiled executable.
Checks remain active under Python's optimization option. Results are
written to \texttt{anc/run\_results/}, or to the directory supplied with
\texttt{--output PATH}. Only a complete successful run prints
\texttt{ALL\_EXACT\_CHECKS\_PASS}.
For the added modular and anti-Ramsey exact-value computations, also run:
\begin{verbatim}
python3 -B anc/verify_v2.py --full
\end{verbatim}
This second driver uses Python 3.10+, g++ (C++17), Node.js and Bash.
It materializes the included source texts in a fresh directory and
compiles the exact programs there. Without the \texttt{--full} option,
it performs the new positive certificate checks only. Only a successful
full extension run prints \texttt{ALL\_V2\_EXACT\_CHECKS\_PASS}.
The sources and data for both commands are included, and neither command
requires a network connection.

\begin{longtable}{>{\raggedright\arraybackslash}p{.43\textwidth}>{\raggedright\arraybackslash}p{.51\textwidth}}
\toprule File (default: \texttt{anc/}) & Role\\\midrule\endhead
\texttt{certificates.json}, \texttt{data.tsv} & Modular partitions, extra
witnesses, projections and signed graph data.\\
\texttt{modular\_words.tex}, \texttt{projection\_table.tex},
\texttt{c3\_witnesses.tex} & Printed certificate tables in \texttt{sections/}.\\
\texttt{independent\_check.py} & Sums, directed differences, convolution,
reverse projection census, graph expansion, forward elimination and
comparison with the printed data.\\
\texttt{modular/upper\_bounds.py} & Complete sum-mask and distance searches
at orders $58,74,81,100$; order-$37$ projections and all lifts.\\
\texttt{modular/upper121.py}, \texttt{modular/upper121\_independent.py} &
Independent complete order-$121$ searches with affine prefix tests.\\
\texttt{modular/upper130\_131.py},
\texttt{modular/}\allowbreak\texttt{upper130\_131\_independent.py} & Independent complete
order-$130$ and order-$131$ searches with affine prefix tests.\\
\texttt{modular/upper155\_sums.py},
\texttt{modular/upper155\_candidates.py} & Independent order-$155$
exclusions by direct sum filtering and the four-family compatibility rule.\\
\texttt{modular/fourteen.py}, \texttt{modular/fourteen\_structure.py} &
Printed bases, class actions and all $512$ lifts of the fixed order-$152$ quotient.\\
\texttt{modular/binary\_lift.py},
\texttt{modular/}\allowbreak\texttt{binary\_lift\_independent.py} & Complete small-domain
checks of the binary criterion and the quotient-partition product count.\\
\texttt{modular/transversal154.py} & Two complete normalized product-group
exclusions for the single-base fourteen-translate construction.\\
\texttt{modular/affine130.py} & Two implementations of both finite
symmetry exclusions, controls, and all prime-order affine cases.\\
\texttt{modular/affine130\_cartesian.py} & Full Cartesian products
of reflection pairs and all affine images of the order-$130$ partition.\\
\texttt{modular/check\_certificates.py} & Independent data validation
and parity contradictions, linked to fresh enumeration output.\\
\texttt{modular/}\allowbreak\texttt{manuscript\_literal\_check.py} & Direct comparison of
the displayed order-$80$ ruler and residual classes, all seven totals,
and the order-$121$, $130$, $131$ and affine-search vectors.\\
\texttt{c3/verify\_profiles.py} & All $34$ unsigned exclusions and
positive controls for twelve surviving profile pairs.\\
\texttt{c3/verify\_signed.py} & Graphs, signed algebra, lift count,
and all $117\,649$ small labelled quotients.\\
\texttt{c3/verify\_tex.py} & Independent reading of the typeset graph
data, forward-pivot ranks and exact identities.\\
\texttt{c3/adversarial\_check.py} & Small complete unsigned and signed
domains, pruning bounds, phase perturbations and invalid controls.\\
\texttt{anti\_ramsey/}\allowbreak\texttt{upper\_unanchored.py},
\texttt{anti\_ramsey/}\allowbreak\texttt{upper\_independent.py} & Two complete eight-point
exclusions, with different graph construction, propagation and traversal.\\
\texttt{anti\_ramsey/}\allowbreak\texttt{witnesses.py},
\texttt{anti\_ramsey/}\allowbreak\texttt{check\_no\_pair\_coloring.py} & Known lower constructions
and the independently checked no-pair graph-colouring certificate.\\
\texttt{anti\_ramsey/}\allowbreak\texttt{independent\_controls.py},
\texttt{anti\_ramsey/}\allowbreak\texttt{regression\_check.py} & Complete actual-colouring checks
on two through five points, adversarial tests and known-value regressions.\\
\texttt{audit/} & Additional affine, prefix-pruning and pair-compatibility
checks, claim register, provenance, proof review and package checks.\\
\texttt{verify.py} & Complete driver and comparison of fresh results.\\
\bottomrule
\end{longtable}

The accepted-node totals, including the initial pair, are $88\,678$
for the order-$37$ projection, $856\,452$ for order $81$,
$5\,882\,486$ for order $100$, $8\,962\,847$ for order $121$,
$19\,904\,274$ for order $130$, and $12\,554\,347$ for order $131$.
The last three counts include the stated affine prefix filtering through
size five or six. Both order-$155$ searches accept $58\,831\,680$
prefixes and find no twelve-point set. Each order-$154$ transversal
implementation attempts $4\,719\,008$ extensions. The depth counts
appear in the proofs. The affine
asymmetry proof additionally exhausts the normalized transversal and
reflection-pair domains, with $1\,861\,667$ and $26\,652$
attempted extensions in each of two implementations. A separate check
tests all $248\,832$ full reflection-pair candidates without recursive
collision pruning.
The $34$ excluded local-profile pairs use $602\,031$ recursive nodes
in the stated implementation. The proofs depend on complete exhausted
domains and safe rejection rules, not on execution time or agreement
with a diagnostic count alone.

The \texttt{recorded/} logs document the actual complete preflight checks.
Their summary records all 33 executed stages and the chosen parallelism.
The driver
never reads them to establish a theorem. It also checks all $32\,766$
subsets at moduli $1$ through $14$ for agreement of Sidon criteria,
and uses deliberately invalid certificates as negative controls.
Additional checks enumerate every $3\times3$ unsigned matrix with
entries $0,1,2$, every $3\times2$ proper-shift-subset quotient,
and every $2\times2$ quotient including full blocks.
Larger signed domains are sampled by a fixed seed and are explicitly
marked as nonexhaustive controls in the output.
These finite cross-checks supplement the general proofs.
The option \texttt{--jobs 4} runs independent checks in up to four
processes; the dependent certificate check waits for its fresh input.
The binary controls exhaust $8178$ nonempty projected subsets for
$1\leq m\leq12$, $797\,148$ bit assignments and $120\,335$
set partitions for $2m\leq10$.
The two eight-point upper searches exhaust respectively $1\,167\,821$
and $804\,960$ states, across all $22$ singleton-group patterns. The
lower witness is checked against all $4139$ nontrivial set partitions.
Independent direct-colouring controls on two through five points inspect
$27\,084$ valid colour partitions, $1\,377\,531$ original partitions and
$71\,886$ domain states over all choices and orders of minimum representatives.
Both upper implementations are also run at the known feasible target $37$;
a relaxation survivor is recorded only as a control, not as a new colouring.
The source is self-contained. The separate complete archive contains
English audit reports, literature-search records and fresh replay logs;
provenance hashes identify the original inputs without embedding their
non-English historical prose. The audit reports its tested domains and
cannot guarantee the absence of every possible error.

\clearpage
\section{Additional pointwise modular chromatic values}
\begin{corollary}[Pointwise modular chromatic values]\label{cor:pointwise}
Let $\chi_S(n)$ denote the minimum number of strong Sidon classes
partitioning $\Z_n$. Then
\[
\begin{array}{c|l}
\chi_S(n)&n\\\hline
13&156\\
14&144,\ldots,154\\
15&155,157,160,169,\ldots,180\\
16&181,182,184,\ldots,192,196,\ldots,208\\
17&221.
\end{array}
\]
This is a list of pointwise values, not a complete classification.
\end{corollary}
\begin{proof}
The positive witnesses at each listed order below 209 are already
in the modular data. Gordon's twelve-mark spectrum
$\{133,156,158,159\}\cup[161,\infty)$ and the thirteen- and
fourteen-mark spectra above give the required upper bound on
individual class sizes, hence the matching lower bound on the number
of classes by counting. In particular, the supplied word at order 156
uses thirteen classes of twelve points; no new priority claim is made
for the previously known finite-field constructions.
At order 221 use the Chinese remainder identification
$\Z_{221}\cong\Z_{13}\times\Z_{17}$. Put
\[
 f=(0,1,0,3,16,7,2,12,12,2,7,16,3).
\]
The seventeen graphs $\{(i,f_i+j):i\in\Z_{13}\}$, $j\in\Z_{17}$,
partition the group. For each nonzero first-coordinate difference
$d$, the thirteen second-coordinate differences
$f_{i+d}-f_i\pmod{17}$ are distinct (checked directly by the
accompanying exact checker). This is precisely the Sidon condition
for the graph, since no nonzero directed difference has first
coordinate zero. The fourteen-mark spectrum excludes any class
larger than thirteen, so at least seventeen colours are needed.
A witness at 221 does not imply a witness at 209.
\end{proof}

\end{document}